\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\vac}{\lvert\varnothing\rangle}
\newcommand{\ZZ}{\mathbb Z}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\hypersetup{pdftitle={Disjoint Cohomology of Elliptic Deligne-Lusztig Varieties in Classical Types},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Disjoint Cohomology of Elliptic Deligne--Lusztig Varieties in Classical Types}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
The alternating cohomology of a Deligne--Lusztig variety
defines a virtual character of a finite reductive group.
Lusztig conjectured that positivity of a Hecke algebra trace
forces even cohomology to be disjoint from the dual of odd
cohomology at minimum length.
In types \(B,C,D,{}^2D\) we classify the elliptic minima
with disjoint cohomology, prove that both parity tests give
the same classification and construct a basis of endomorphisms
from braid centralizers in the disjoint cases.
We compute the first nonzero even moment of the weight
pairings in all other cases and exhibit positive classes
violating both parity tests for every field size, with
unbounded order of the first such moment.
\end{abstract}

\section{Introduction}\label{intro}

Let \(G\) be a connected reductive group over an algebraic
closure of a finite field, and let \(F\) be a Frobenius
endomorphism defining an \(\mathbb F_q\)-structure. Write
\(\Gamma=G^F\) and let \(\theta\) be the induced automorphism of
the based Weyl group \(W\). For \(w\in W\) the Deligne--Lusztig
variety \(X(w)\) consists of flags \(A\) in relative position
\(w\) to \(F(A)\). Deligne and Lusztig \cite{DL} used the
alternating sum of its compactly supported cohomology to construct
characters of \(\Gamma\). For the individual cohomology groups,
Lusztig's calculations for Coxeter elements and for the longest
element exhibit a striking constraint on the constituents
\cite{LusCox,Luslongest}. Each irreducible representation occurs
in at most one degree. Throughout, disjointness refers to the
absence of a common irreducible constituent over
\(K=\overline{\mathbb Q}_\ell\), \(\ell\nmid q\), after forgetting
the action of Frobenius.

There are two reasons to study this property for more general
elements. One comes from the theory of generic blocks
\cite{BMM,BM97}. Braid correspondences give endomorphisms on
cohomology, and disjointness controls the dimension of the algebra
they can generate. Digne, Michel and Rouquier \cite{DMR} studied
the cohomology of positive braids and its character graded by
weights. The cyclic flag maps and their role for regular
elements were developed in \cite[\S2.A]{BM97}, \cite[\S\S5.1--5.2]{DMR}
and \cite{DMEnd}. Digne and Michel \cite{PDM} developed
the parabolic construction. Bonnaf\'e, Dudas and Rouquier \cite{BDR} proved
invariance under braid conjugacy and the degree shift for
multiplication by the full twist. Here a positive braid is a
word in the simple generators modulo the braid relations. The
lift of a Weyl group element uses a reduced expression, and
the full twist is the square of the lift of the longest element.
A root of order \(d\) has twisted \(d\)-th power equal to the
full twist, with the diagram action factored out. A good root
is a lift whose successive twisted Weyl powers through
\(\lfloor d/2\rfloor\) have additive lengths. In the
relative version one divides by the full twist of the Levi.
For a fourth root in split \(D_4\), with two negative cycles
of length two, Digne and Michel \cite[Propositions~12.1--12.3
and Theorem~12.4]{DMEnd} determined the centralizer action
and the cohomology.
Non-extendability means that prefixing a positive Levi braid
cannot give the same period and power for a proper subdiagram
of the Levi stable under \(\theta^d\)
\cite[Definitions~1.0.2 and 3.2.1--3.2.2]{Eteve}.
For regular orders, Eteve
\cite[Theorem~1.0.7]{Eteve} proves disjointness for suitable
representatives of roots of the full twist. Theorem~1.0.8
there states surjectivity of the braid centralizer action
for good roots in the split case, and Theorem~1.0.9 treats
non-extendable parabolic roots with \(2k\le d\), where \(d\)
is the period and \(k\) the power of the relative full twist.
A more general assertion for non-extendable periodic elements,
including an identification of the endomorphism algebra, is
part of the proposed proof in B.~Zhang \cite[Theorem~85.1]{BZhang}.
Our proofs do not require that assertion.
The two Bruhat inequalities we use are exactly
\cite[(32.2)]{BZhang}. Lemma~32.3 there states a stronger
vanishing on the torus cover with modular coefficients.
We develop the support argument of \cite[\S3.3]{Eteve}
on ordinary flags to track individual endomorphisms.
We then verify the criterion for signed cycle lists with
several distinct lengths.

The other reason comes from Lusztig's conjecture
\cite[\S\S6--7]{LusPos}. For a nonidentity conjugacy class,
positivity means that the trace of \(h\mapsto T_w hT_{w^{-1}}\)
in the equal-parameter Hecke algebra has nonnegative coefficients
at a minimum-length element \(w\). Here the generators have
eigenvalues \(u,-1\), so our \(u\) is \(v^2\) in that reference.
For split simply connected \(G\) with irreducible Weyl group,
Lusztig conjectured in \S7(b) that positivity implies
disjointness of even cohomology from the dual of odd
cohomology, and suggested the version without the dual in
\S7(c).
The classification problem for positive classes is also posed
in \cite[Problem~236*, or \S3(d) in the preprint]{LusProblems}. The ellipticity theorem
\cite[Theorem~1.1(A)]{ZClass} reduces it in the classical
types to cycle data. For signed types \cite{ZPart} gives,
among other results, an exact three-part criterion in \(B,C\)
and sufficient conditions for positivity under dilation.
Recall that weight \(j\) is characterized by absolute
value \(q^{ej/2}\) for an eigenvalue of \((F^e)^*\),
where \(e\) is a common defining power. On \(X(w)\) let
\(U_j\) be the alternating sum of the generalized eigenspaces
of weight \(j\), considered as a virtual \(\Gamma\)-character.
Write \(\langle\, ,\,\rangle_\Gamma\) for the character inner
product. We use the weight pairings and their even moments
\[
 G_{ab}=\langle U_{2a},U_{2b}\rangle_\Gamma,\qquad
 D_r=\sum_{a,b}(a-b)^{2r}G_{ab}\quad (r\ge1).
\]
Passing to the trace collects together different pairs of weights.
Keeping both weights gives a symmetric matrix. We determine how
cancellation along its diagonals depends on the cycle lengths.
The three-part formula of \cite{ZPart} then permits us
to identify exactly which positive triples fail the parity
conditions. The unbounded examples below involve lists of
arbitrary length.

Recall that a twisted conjugacy class consists of the elements
\(xw\theta(x)^{-1}\), \(x\in W\). It is elliptic if
\(w\theta\) has no fixed vector other than zero in the real
reflection representation. Minimum length refers to the ordinary
Coxeter length of \(w\). We use the structure of these minima
developed by Geck and Pfeiffer \cite{GP} and He and Nie
\cite{HN}. For the converse implication we use signed Hecke
characters in the conventions of the ribbon rules of Halverson
and Ram \cite{HRclassical,HR}. The full character table of
\(\Gamma\) will not be needed.

In types \(B_n,C_n\) we take \(n\ge1\) and split Frobenius.
In type \(D_n\) we take \(n\ge4\) and allow split Frobenius or
the standard diagram involution, including its renumberings
in rank four. In signed coordinates \(w\theta\) is a signed
permutation. A cycle is negative if the product of its signs
is \(-1\). Ellipticity means that all cycles are negative.
For each length \(b\) let \(u_b\) count those cycles and put
\[
             M(b)=\sum_{a<b}a u_a,\qquad k(b)=\sum_{a<b}u_a .
\]
Write \(\delta=1\) for \(B,C\) and \(\delta=0\) for both
forms of \(D\). Denote the Artin braid group by \(\mathbb B\)
and the positive lift of \(w\) by \(\mathbf w\).
The centralizers \(C_W(w\theta)\) and
\(C_{\mathbb B}(\mathbf w\theta)\) are taken in the indicated
groups, with the diagram action on their generators.

\clearpage
\begin{theorem}\label{mainI}
Let \(w\) have minimum length in an elliptic twisted class of
one of these types. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each \(b\) with \(u_b>0\), either \(b>M(b)\), or
      \(\delta=0,\ b=M(b)\) and \(k(b)\) is even.
\item The groups \(H_c^i(X(w),K)\) are pairwise disjoint
      for distinct \(i\).
\item Even and odd cohomology are disjoint.
\item Even cohomology and the linear dual of odd cohomology
      are disjoint.
\end{enumerate}
Call a cycle list satisfying \textup{(i)} \emph{separated}.
Under these conditions the braid centralizer acts on total
cohomology and its group algebra maps onto the algebra of
\(\Gamma\)-endomorphisms. A basis of this algebra consists of
operators indexed by \(C_W(w\theta)\), and its dimension is
\[
                    2^{\delta-1}\prod_{b:u_b>0}(2b)^{u_b}u_b! .
\]

For a nonseparated list, the first \(r\ge1\) with
\(D_r\ne0\) is the least of the following integers, and
\((-1)^rD_r>0\). Choose any occurring length \(d\) and
any submultiset \(J\) of the shorter cycles. Use \(|J|\)
if their sum exceeds \(d\). At equality use \(|J|-1\) for
odd \(|J|\), or \(|J|\) for even \(|J|\) in \(B,C\) only.
All other choices are omitted.

The positive class with cycle
lengths \(3,1,1,1\) in type \(C_6\) has \(G_{5,9}=-1\)
and fails both parity tests for \(\operatorname{Sp}_{12}(q)\)
for every prime power \(q\). For each \(m\ge2\) there is
a list of \(m+1\) lengths of greatest common divisor one
such that every positive integral multiple of the list
is positive in \(B,C\) and has first nonzero moment \(D_m\).
\end{theorem}

Section~\ref{prelim} fixes the cohomological and character
conventions. Section~\ref{flag:section} deduces disjointness
from two Bruhat inequalities. In Section~\ref{ord:section}
we construct a minimum-length representative by ordering
coordinates in each cycle block and prove the two inequalities
force commutation. Section~\ref{gen:section} constructs the
endomorphisms and computes their leading components.
Section~\ref{p3:section} proves the converse. In particular
Theorem~\ref{p3:necessary} expresses the index of the first
nonzero even moment by a minimum over submultisets of shorter cycles.
Section~\ref{mag:section} computes its value by an explicit
sum of squares and exhibits the loss of information on passing
to the one-variable trace. Proposition~\ref{shellI:exact}
determines the entire Laurent polynomial near equality.
The paper concludes with applications
to the positive classes of \cite{ZClass,ZPart}.

\medskip
\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent\emph{Accompanying archive.} \texttt{Elliptic\_checks.zip}.

\section{Preliminary}\label{prelim}

\subsection{Flags, words and the rational structure}
Let \(G\) be connected reductive over
\(\overline{\mathbb F}_q\), let \(F\) be the Frobenius of
an \(\mathbb F_q\)-form and \(\Gamma=G^F\).
Choose an \(F\)-stable Borel subgroup \(B\) and an \(F\)-stable
maximal torus \(T\subset B\). Write \(U\) for the unipotent
radical of \(B\), \(\mathcal B=G/B\) for the flag variety,
\(W=N_G(T)/T\), \(S\) for the set of simple reflections,
\(\ell(w)\) for the length, and \(N=\dim\mathcal B\) for the
number of positive roots. A dot over a Weyl element denotes a
representative in \(N_G(T)\). The action on \(W\) induced by
\(F\) is written \(\theta\). For two flags represented by
\(gB,hB\) the relative position is \(w\) when
\(g^{-1}h\in B\dot w B\). This is well defined by Bruhat
decomposition. We use the conventions and the elementary
structure theory in \cite{Springer,GP,Bjorner}.

The Bruhat order \(x\le w\) means that a reduced expression
for \(w\) contains a reduced expression for \(x\) as a
subword. Equivalently \(B\dot xB\subseteq\overline{B\dot wB}\).
The set of second flags in position \(w\) from a fixed first
flag is an affine space of dimension \(\ell(w)\). In a product
of positions with additive lengths the intermediate flags are
uniquely recovered from the two ends. Indeed the multiplication
of the corresponding root subgroups in the order of a reduced
expression is the affine coordinate isomorphism onto the cell.
The flags which may differ at just one step of type \(s\)
form the projective line called an \(s\)-panel.
For \(I\subseteq S\), \(W_I\) is generated by \(I\) and
\(P_I=BW_IB\) is the corresponding parabolic subgroup, with
Levi subgroup \(L_I\) containing \(T\) and unipotent radical
\(U_I\). In formulas for a Poincar\'e polynomial we write
\(P_I(z)=\sum_{x\in W_I}z^{\ell(x)}\) with its argument.

The Artin braid group has one generator \(\mathbf s\) for
each \(s\in S\) and the alternating relations of length
\({\rm ord}(st)\) for \(s\ne t\). Its positive monoid uses the
same presentation without inverses and embeds in the group
by \cite[Theorem~1.1]{Paris}. The positive lift
\(\mathbf w\) of \(w\) uses any reduced expression, by the
word theorem. Write \(\Delta=\mathbf w_0\) for the lift of
the longest element, \(\pi=\Delta^2\), and
\(\beta\) for the projection to \(W\). They are the half
twist, full twist and underlying Weyl element in the
terminology used below. A positive word \(\mathbf b\) has
length \(L\) given by its number of letters, which need not
equal \(\ell(\beta(\mathbf b))\).
Products of kernels and lists of steps are written in
chronological order. In explicit signed permutations the
rightmost map acts first on a vector.

For \(\mathbf b=\mathbf s_1\cdots\mathbf s_L\), the gallery
\(X_F(\mathbf b)\) is the locally closed subvariety of
\(\mathcal B^{L+1}\) on which
\(B_L=F(B_0)\) and
\(\operatorname{pos}(B_{i-1},B_i)=s_i\).
A closed step, occasionally underlined, replaces its last
condition by \(\operatorname{pos}(B_{i-1},B_i)\le s_i\).
An actual equality identifies the corresponding closed
subvariety with the gallery with that letter deleted.
The empty word gives \(\mathcal B^F\).
The action of \(\Gamma\) on all flags simultaneously
preserves each condition. For open steps the reduced-cell
isomorphism gives the braid relations on galleries and
identifies \(X_F(\mathbf w)\) with
\(\{A\in\mathcal B:\operatorname{pos}(A,F(A))=w\}\).
We omit the subscript when \(F\) is clear.
These are the gallery conventions of \cite{DL,DMR,PDM}.

\subsection{Cohomology and disjointness}
All varieties in cohomology are taken over the algebraic
closure. Put \(K=\overline{\mathbb Q}_\ell\) with
\(\ell\nmid q\). We use compact supports unless indicated
otherwise. A shift \([a]\) on a complex means
\(H^i(C[a])=H^{i+a}(C)\). Take a positive integer \(f\) such
that \(F^f\) is split and fixes all step types. Put
\(Q=q^f\) and \(\Phi=(F^f)^*\). The Tate twist \(K(-1)\)
has eigenvalue \(Q\). A weight \(j\) means the absolute
value \(Q^{j/2}\) at a complex embedding of the eigenvalues.

Taking a further power has no effect on the weight. It does
not change the finite group acting on the variety.

Here are the cohomological facts we use
\cite{Milne,DeligneWeilII,DeligneCycles,BBDperverse}.
For an open set and its closed complement, extension by zero
on the open set, the constant sheaf on the whole space and
the constant sheaf on the closed set form a triangle in that
order. Applying compactly supported cohomology gives the
localization sequence. A finite stratification by successive
closed unions gives the corresponding filtration and spectral
sequence. Products use the K\"unneth isomorphism, with the sign
\((-1)^{ab}\) for interchanging classes in degrees \(a,b\).
Finite universal homeomorphisms induce equivalences on the
\'etale sites. Smooth and proper base change and the
projection formula are used with their usual derived
interpretations. For a smooth variety of pure dimension \(d\),
the dualizing complex is \(K[2d](d)\).
In particular \(H_c^{2d-i}(X)\simeq H^i(X)^\vee(-d)\).
Smooth proper cohomology in degree \(j\) is pure of weight
\(j\), and on an arbitrary variety \(H_c^i\) has weights at
most \(i\). Taking a generalized eigenspace is exact on finite
dimensional spaces, so one can work one weight at a time in
all the sequences used below. Purity by itself does not
exclude a Jordan block.

Write \(\operatorname{Gr}^W_j\) for the sum of the generalized
eigenspaces of weight \(j\) over \(K\).

The ordinary character pairing is denoted by
\(\langle\, ,\,\rangle_\Gamma\). The virtual character
\(R_X=\sum_i(-1)^i[H_c^i(X)]\) will be written \(R_w\)
for \(X(w)\). An irreducible is unipotent when it has
nonzero pairing with some \(R_w\). All constituents
of the gallery complexes lie in this set
\cite[Proposition~3.3.10]{DMR}. In particular, one can detect
the labels using finitely many ordinary words.

Two representations are disjoint if they have no common
simple constituent. For a gallery, degree disjointness means
disjointness of \(H_c^i\) and \(H_c^l\) for every \(i\ne l\).
Parity disjointness compares the sum over even \(i\) to the
sum over odd \(i\). Dual parity disjointness takes the linear
dual of the second sum. These definitions concern
\(\Gamma\)-modules after forgetting Frobenius.
We write \(\operatorname{End}_\Gamma(H_c^\bullet(X))\)
for all equivariant endomorphisms of the ungraded direct sum.
If \(E_\rho,O_\rho\) count copies in the two parities, then
\begin{equation}\label{pre:defect}
 \dim\operatorname{End}_\Gamma(H_c^\bullet(X))
       -\langle R_X,R_X\rangle_\Gamma
                    =4\sum_\rho E_\rho O_\rho .
\end{equation}
Indeed the first term is \(\sum_\rho(E_\rho+O_\rho)^2\)
and the second is \(\sum_\rho(E_\rho-O_\rho)^2\) by
semisimplicity. For an ordinary position the second term is
\(|C_W(w\theta)|\) by Deligne--Lusztig orthogonality
\cite{DL}. Here
\(C_W(w\theta)=\{x\in W:xw=w\theta(x)\}\).

\subsection{The geometric operations}

We recall the particular consequences of the sheaf formalism
that will be used in the construction of operators
\cite{Milne,DeligneCycles,BBDperverse,BDR}. Write
\(\mathbb D_Z\) for Verdier duality, and \(R\mathcal Hom\)
and \(R\operatorname{Hom}\) for internal and global derived
Hom. For an inclusion \(i:Y\hookrightarrow Z\), sections of a
complex \(J\) with support on a closed \(Y\) are
\(R\Gamma(Y,i^!J)\). For locally closed \(Y\) the same expression
is formed in an open neighbourhood in which it is closed.
This convention gives the localization triangle when a locally
closed piece is added to a closed union. For a smooth map \(p\)
of relative dimension \(d\), \(p^!=p^*[2d](d)\).
In particular the cohomology class of a section of a smooth
map of relative dimension \(d\) has degree \(2d\) and twist
\(d\) with support on that section. Its trace on each fibre is
one. We use the projective bundle formula in the form
\(H^\bullet(\mathbb P^r,K)=K[h]/(h^{r+1})\) after suppressing
Tate twists, where \(h\) is the hyperplane class of degree two.

The Lang map \(g\mapsto g^{-1}F(g)\) on a connected algebraic
group is a finite \'etale covering with deck group \(G^F\)
acting by left translations \cite{Lang}. For any finite group
acting freely with such a quotient, descent of cohomology is
given by invariants, since averaging is exact over \(K\).
A kernel means a constructible complex on a product of two
flag varieties. Composition integrates the tensor product
over the middle flag. The normalization is fixed below.
The braid relations for the positive kernels use the gallery
identifications, with the coherent multiplication isomorphisms
of \cite[\S\S1.1--1.2]{BDR}.

\subsection{Twisted conjugacy and characters}

A \(\theta\)-twisted conjugation of \(x\) by \(a\) sends it
to \(a x\theta(a)^{-1}\). The theorem on minimal elements of
He and Nie \cite[Theorems~3.1--3.2, Corollaries~4.3--4.4]{HN}
has the following consequences. In any twisted class its
minima are connected by steps \(y=a x\theta(a)^{-1}\)
with \(\ell(x)=\ell(y)\) in which \(ax\) or
\(x\theta(a)^{-1}\) is a length-additive product. These are
elementary strong twisted conjugations. Two minima of an elliptic
twisted class are connected by simple twisted conjugations
preserving length. Paths of such conjugations based at a
minimum map onto its twisted centralizer by multiplication of
the conjugating reflections, in order of application to the
element. The path maps to the Weyl group and braid group
and the surjectivity question originate in
\cite[\S\S1.1--1.2]{LusPath}. We will also use the chamber argument of He and Nie with prescribed
end chambers to control the length of a path.

A partition of \(n\) is a nonincreasing sequence of nonnegative
integers with finite sum \(n\), trailing zeros being omitted.
Its diagram has boxes \((i,j)\) for \(1\le j\le\lambda_i\),
with rows numbered from the top. A pair of diagrams is ordered.
The content of a box is \(j-i\). The empty diagram is denoted
by \(\varnothing\).

For a weight \(j\), let \(U_j\) be the alternating sum of the
weight-\(j\) parts of the cohomology of \(X(w)\). The equal-parameter
Hecke algebra with formal parameter \(u\) has standard elements
\(T_y\), with \(T_aT_b=T_{ab}\) for length-additive products
and \((T_s-u)(T_s+1)=0\) for simple \(s\). Tits' deformation theorem
\cite[Theorem~7.4.6]{GP} identifies the simple characters
of the split generic algebra with those of the split
semisimple specialization at \(u=1\). It applies to a
deformation over a local ring with these two split
semisimple fibres, by reducing a stable lattice modulo the
maximal ideal. We give explicit lattices in the signed
case below. We recall exactly the
character-theoretic inputs we use. The weighted trace formula of
Digne, Michel and Rouquier \cite[Corollary 3.3.8(i)]{DMR} reads
\begin{equation}\label{p3:dmr}
 \sum_j U_j u^{j/2}=
 \sum_{E\in\operatorname{Irr}(W)^\theta}
    R_{\widetilde E}\operatorname{Tr}(T_w\theta\mid\widetilde E_u).
\end{equation}
Here \(\widetilde E\) is an extension by \(\theta\) and the deformation
\(\widetilde E_u\) has the same choice at \(u=1\). In the involutive
case changing its sign changes both factors. The almost character
\(R_{\widetilde E}\) is the average of \(R_z\), \(z\in W\), with
coefficients \(\operatorname{Tr}(z\theta\mid\widetilde E)/|W|\)
in the real conventions below. Throughout this paper
\(\theta^2=1\). The Deligne--Lusztig orthogonality
formula \cite[Theorem~6.8]{DL} gives
\[
 \langle R_y,R_z\rangle_\Gamma
      =\#\{x\in W:x y=z\theta(x)\}.
\]
Thus the \(R_{\widetilde E}\) are orthonormal by matrix coefficient
orthogonality on \(W\), applied with the intertwining involutions.
For instance the coset inner product of two extended characters
vanishes for distinct underlying modules and for one module of
dimension \(r\) equals \(r^{-1}\operatorname{Tr}(\theta\theta^*)=1\).

For a gallery with some closed letters the same formula holds
with \(T_w\) replaced by the ordered product of \(T_s\) for
strict steps and \(1+T_s\) for closed steps. In particular
when every letter is closed, cohomology in each degree
affords a rational-valued character \cite[Proposition~3.3.10(ii)]{DMR}.
For the use of characters we identify the roots of unity in \(K\)
with complex roots of unity using a fixed embedding.

\subsection{Galleries, kernels and changes of representative}\label{preI:braid}

Write \(Z=\mathcal B\) and \(O_y\subset Z^2\) for the locus
of pairs of relative position \(y\). The subgroup fixing a pair
is connected. After simultaneous translation it is
\(B\cap{}^{\dot y}B\), generated by \(T\) and the root subgroups
positive in both systems \cite{Springer}. A right \(H\)-torsor
is a morphism locally isomorphic in the \'etale topology to
projection from a product with \(H\), with the right translation
action. All algebraic groups used as torsor groups below are
smooth. For an equivariant complex, pullback by the action
agrees with pullback by the projection, compatibly with
multiplication in the group. We use both \(G\)-equivariant
kernels and their restrictions to \(\Gamma\)-equivariant ones.
We work with the equivariant derived category, that is,
complexes on the quotient stack \([X/H]\). An object of this
stack over a scheme \(S\) is an \(H\)-torsor on \(S\)
equipped with an equivariant map to \(X\). In particular a right
\(H\)-torsor \(P\to S\) gives the associated space
\(P\times^H X\), the quotient by
\((p,x)\mapsto(ph,h^{-1}x)\). An equivariant complex on
\(X\) pulls back to this space, and restriction to a
fibre after trivializing the torsor recovers that complex.
The same operations and smooth base change apply in this
description \cite[\S\S8--9 and 12.1]{LO}.

For \(j_y:O_y\hookrightarrow Z^2\) write
\(D_y=j_{y!}K[\ell(y)]\) and \(E_y=Rj_{y*}K[\ell(y)]\),
the standard and costandard kernels. Their product is
convolution \(ML=Rp_{13!}(p_{12}^*M\otimes p_{23}^*L)\)
on the triple flag variety, with diagonal kernel as unit.
In this convention \(D_y\) is invertible with inverse
\(E_{y^{-1}}\) when constant Tate twists are suppressed.
For length-additive products \(D_aD_b=D_{ab}\), with
the analogous formula for costandards. We use the coherence
of the positive multiplication maps
\cite[Application~2 and Th\'eor\`eme~1.5]{DeligneBraid}
and the kernel conventions of \cite[\S\S1.1--1.2]{BDR}
with their common dimension shift removed. For the support
calculation the relevant extremal terms are those of
\cite[Lemmas~3.3.1 and 3.3.6--3.3.8]{Eteve}. Products
of two standards have indices at least the Weyl product,
while mixing a standard with a costandard gives the reverse
bound on support. Section~\ref{flag:section} proves the
precise assertions for ordinary kernels on a fixed fibre.

In addition to the operations above we use
\(R\mathcal Hom(M,L)=\mathbb D(M\otimes\mathbb D L)\),
the adjunction \(Rf_!\dashv f^!\) and compatibility of
counits with composition \cite{Milne,BBDperverse}.
For a split torus of rank \(r\) we use the free actions on
\((\mathbb A^{a+1}\setminus\{0\})^r\), with quotient
\((\mathbb P^a)^r\), as finite approximations to the
classifying space. A character \((m_1,\ldots,m_r)\)
defines a line bundle with first Chern class
\(\pm\sum m_i h_i\), with a common sign according to
the choice of action. This follows from the tautological
line bundles and the tensor product formula for first
Chern classes \cite{DeligneCycles}. A nowhere vanishing
section trivializes a line bundle and kills its first
Chern class.

The positive half twist conjugates \(\mathbf s\) to the
positive generator for \(w_0sw_0\). Indeed factor
\(\mathbf w_0=\mathbf s\,\mathbf{sw_0}
=\mathbf{sw_0}\,\mathbf{w_0sw_0}\) and multiply by
the respective generator. Thus \(\pi\) is central,
is fixed by \(\theta\), and is divisible on either side
by every positive generator. The braid relations and
these facts are used with the projection
\(\beta:\mathbb B\to W\). For a positive gallery of
word \(\mathbf a\mathbf b\), passing the \(\mathbf a\)
steps across the endpoint applies \(F\) to the moved flags,
giving word \(\mathbf b\theta(\mathbf a)\). The induced
maps on cohomology are invertible as complementary moves
compose to Frobenius. These are the cyclic maps of
\cite[\S2.A]{BM97} and \cite[\S5.2.1]{DMR}.
Convolution on the Frobenius graph has the corresponding
cyclic isomorphism \cite[Proposition~2.4]{BDR}, and
conjugate positive braid lifts in the Frobenius coset give
isomorphic cohomology in every degree
\cite[Theorem~4.1]{BDR}. In Section~\ref{gen:section}
we compare the actual maps. For the correspondence
between a cyclic map and the trace construction on the cover
see also \cite[Lemma~2.2.9]{Eteve}.

For comparison with the vanishing in
\cite[(32.2)--(32.3), Lemma~32.3, \S32.5 and Lemma~45.3]{BZhang},
write \(T^{wF}\) for the fixed points of \(\operatorname{Ad}(\dot w)F\)
on \(T\). The variety
\[
 Y(\dot w)=\{gU:g^{-1}F(g)\in U\dot wU\}
\]
is a right \(T^{wF}\)-torsor over \(X(w)\)
\cite[\S1]{DL}. Under the implication
\eqref{flag:order} for every \(x\in W\), the assertion there is that the
complex of the cover has no maps to nonzero shifts of
itself in the homotopy category of bounded complexes of
projective modules for the finite group, over a splitting
field of characteristic \(\ell\).
Here is the comparison of coefficients. Use the integral
complex of \cite[Theorems~3.2 and 3.5]{Rickard},
as in \cite[\S32.5]{BZhang}, over the integers
\(\mathcal O\) of a sufficiently large finite extension of
\(\mathbb Q_\ell\). It is projective term by term over
\(\mathcal O\Gamma\), since the stabilizers on the cover
are subgroups of conjugates of \(U\), of order prime to
\(\ell\). Its endomorphism complex is finite free over
\(\mathcal O\) and reduces to the endomorphism complex
of the reduction. In each degree its cohomology modulo the
maximal ideal injects into the cohomology after reduction,
by the exact sequence for multiplication by a uniformizer.
Thus the quoted vanishing would imply the same vanishing
over \(K\) by Nakayama's lemma and scalar extension. It
passes to the torus-invariant summand by averaging over
\(K\), hence gives disjointness by semisimplicity. We
include this comparison to specify the relation between
the results. Our argument below uses only coefficients
of characteristic zero.

A reflection hyperplane is the kernel of a root. A chamber
is a connected component of the complement of these
hyperplanes in the real reflection representation. Two
chambers are adjacent if they share a wall. A gallery of
chambers is a sequence of adjacent chambers, and its shortest
possible length is the number of hyperplanes separating
its ends \cite{Bjorner}. We will use the wall calculation
of \cite[Lemma~2.1 and Propositions~2.2--2.3]{HN}. For a
regular vector on a rotation space of angle \(\vartheta\)
in \([0,\pi]\), the chamber distance to its image is
\(\vartheta/\pi\) times the number of hyperplanes when
the space meets the interior of that chamber. The argument
counts crossings of the corresponding arc. For paths in
the braid group the additive record of signed crossings
is the cocycle of \cite[Proposition~2.1]{DigneCocycle}.
It takes a positive generator
to its wall and satisfies \(N(ab)=N(a)+\beta(a)N(b)\)
in the free abelian group on the walls.
For a related presentation of pure braid groups see
Digne and Gomi \cite{DigneGomi}.

\subsection{Negative cycles and their Hecke modules}\label{preI:signed}

A signed permutation acts on \(e_1,\ldots,e_n\) by
\(e_i\mapsto\eta_i e_{\sigma(i)}\) with \(\eta_i\in\{1,-1\}\).
Put \(t(e_1)=-e_1\) with \(t\) fixing the other basis
vectors, and let \(s_i\) exchange \(e_i,e_{i+1}\).
For \(\delta=1\) take all signed permutations, and for
\(\delta=0\) those with \(\prod_i\eta_i=1\).
An elliptic class is represented in the signed group by
negative cycles of lengths
\(\lambda=(\lambda_1\ge\cdots\ge\lambda_r>0)\).
For \(\delta=0\) use the odd sign coset for the ordinary
graph involution. More precisely put \(\epsilon=1\) for
\({}^2D_n\) and \(\epsilon=0\) otherwise, so that
\(\theta=\operatorname{Ad}(t^\epsilon)\) and \(w\theta\)
is represented by \(wt^\epsilon\).
The walls \(x_i=0\) are coordinate walls and
\(x_i=\pm x_j\) for \(i\ne j\) are pair walls. Take the
chamber \(0<x_1<\cdots<x_n\) in \(B,C\). For \(D\)
omit the coordinate walls and take
\(|x_1|<x_2<\cdots<x_n\), which is preserved by \(t\).
A positive root has positive value on the chamber, so the
positive pair roots are \(e_j\pm e_i\) for \(j>i\).
A root is inverted when its image is negative. The length
is the number of inverted positive roots, counting only
the pair roots for \(D\) \cite[Chapters~1 and~8]{Bjorner}.
We put \(\kappa_\delta=2^{1-\delta}\).

For such a list the minimum number of inversions on roots
supported on two coordinates is
\(n-r+2\sum_i(i-1)\lambda_i\), and the minimum on coordinate
roots is \(r\). Both are attained at the same element by
\cite[Lemmas~3.2--3.3]{HartRowley}, reversing the order of
the negative cycle lengths in that reference. The separate
counts allow us to work in either sign coset of \(D\).
For the consecutive blocks in the split groups see also
\cite[\S\S2.2--2.3]{LusUnip}.

For nested diagrams \(\mu\subseteq\lambda\), the skew
diagram \(\lambda/\mu\) consists of the boxes left after
removing \(\mu\). Adjacency means sharing an edge. A ribbon
is a connected skew diagram without a square of four boxes.
Its height is one less than its number of rows. Its northeast
box is the rightmost box in the top row. A box is addable
when adjoining it gives a diagram. Standard fillings are
linear extensions of the order generated by moving to the
right or down within each diagram. Swapping consecutive
entries is allowed if the new filling is standard.

For a real parameter \(u>1\) let \(T_i=T_{s_i}\) and \(T_0=T_t\), using
\[
 (T_0-u^\delta)(T_0+1)=0,\qquad (T_i-u)(T_i+1)=0\quad(i>0)
\]
in the signed permutation algebra. Thus \(\delta=0\) uses the auxiliary type \(B\) algebra with \(T_0^2=1\).
Its subalgebra fixed by \(\xi(T_0)=-T_0,\ \xi(T_i)=T_i\) for \(i>0\) is the equal-parameter type \(D\) algebra. Indeed, the fixed basis elements are precisely those of even sign parity. Right multiplication by \(T_0\) simply changes the label \(x\) to \(xt\). Multiplication of a chamber label by \(t\) crosses only a coordinate wall, while multiplication by \(s_i\) crosses only a pair wall. Counting separating pair walls therefore gives the type \(D\) multiplication rule on even labels for \(T_i\) and also for \(T_0T_1T_0\), with the middle step giving the change of length in the latter case. This proves the identification on the standard bases.

We recall the seminormal model of
\cite[(2.1)--(2.6), Theorem~2.4 and Proposition~2.7]{HR}. Write \(v=\sqrt u\).
The ordinary generators of that paper are \(v^{-1}T_i\)
with their indices increased by one, while the first generator
is \(T_0\). Use the two parameters \(u^\delta,-1\).
A bipartition \((\alpha,\beta)\) is a pair of diagrams
\(X,Y\) of total size \(n\). A standard bitableau fills
them with \(1,\ldots,n\), increasing along each row and down
each column. At \((i,j)\) the content is \(j-i\) and the
residue is \(u^{\delta+j-i}\) in \(X\) or \(-u^{j-i}\) in \(Y\).
On a standard bitableau \(T_0\) acts by the residue of \(1\).
The elements
\[
        L_1=T_0,\qquad L_{i+1}=u^{-1}T_iL_iT_i
\]
act diagonally by the residues of their entries.
For consecutive residues \(x,y\) the diagonal coefficient
of \(T_i\) is \(A(x,y)=(u-1)y/(y-x)\), and the coefficient
of an allowed swap is \(1+A(x,y)\).

The identities are rational in the original parameters.
Substitution introduces no pole for \(u>1\), since consecutive
entries in one diagram cannot lie on the same diagonal
(the rectangle between two such boxes contains intervening
entries).
For allowed swaps the residues have opposite signs or
their contents differ by at least two, so \(-1<A<u\).
The simple modules stay distinct and irreducible. Indeed
the joint eigenvalues of the \(L_i\) distinguish all
fillings since addable residues are distinct. Projection
to these eigenspaces and the nonzero swap coefficients
give the matrix units within each shape, as two linear
extensions are connected by interchanging adjacent incomparable
entries. The sum of the squared dimensions is unchanged
from the generic model. The same argument gives a split
algebra over \(\mathbb C(u)\). Before symmetrizing, the matrices
are regular over the local ring
\(\mathbb C[u,u^{-1}]_{(u-1)}\). For residues of the same
sign and contents \(a,b\), \(A\) tends to \(1/(b-a)\),
and for opposite signs it tends to zero. The specialized
algebra is the split group algebra over \(\mathbb C\).
Tits' deformation theorem \cite[Theorem~7.4.6]{GP} therefore
identifies the labels in this model with those at \(u=1\).

One can use a basis in which all generators are symmetric.
In fact \(A(y,x)=u-1-A(x,y)\). Rescale each basis vector so
that the ratio of the new scale to the old scale on swapping
\(x,y\) is \(\sqrt{(1+A)/(u-A)}\), using the positive root.
The ratio depends only on the ordered pair of boxes and is
inverted by the reverse swap. Around any closed path the
two orders of each swapped pair therefore cancel. The new
coefficient is \(\sqrt{(1+A)(u-A)}\). For \(\delta=0\) these
symmetric formulas are unchanged by simultaneous negation
of both residues.

In that case diagram interchange implements \(\xi\).
Unequal diagrams give two matrix summands exchanged by
\(\xi\), hence one simple module of the fixed algebra.
For equal diagrams the interchange \(\Omega\) is an
orthogonal involution on the same module. The fixed algebra
on this summand is the direct sum of the two full matrix
algebras on its eigenspaces, giving the two split labels.
The same interchange is a constant permutation of bitableaux
before symmetrization. Its idempotents \((1\pm\Omega)/2\)
and the action of \(T_0\) on the unequal shapes thus
specialize as well. This is also the index-two case of \cite[Lemma~3.6, (3.10) and Theorem~3.11]{HR}.

In type \(D\) conjugation by \(T_0\) induces the diagram
automorphism. It exchanges the two eigenspaces of \(\Omega\),
since it anticommutes with \(\Omega\). It preserves each label for
unequal diagrams, for which the two ordered shapes give the two
extensions. This describes exactly the coset characters needed in
\eqref{p3:dmr}.

In this normalization the operator for a negative block of
length \(d\) starting after \(m\) coordinates is
\[
             u^m L_{m+1}T_{m+1}\cdots T_{m+d-1}.
\] The character rule of
\cite[Proposition~2.12 and Theorems~2.15, 2.17]{HR}
sums over chains of intermediate shapes and multiplies
the contributions of their successive differences.
For this block only a single ribbon in one diagram is
allowed. Its factor is \(u^m\) times the northeast
residue and the sign \((-1)^{\rm height}\)
\cite[\S\S2.4--2.6]{ZClass}. We detail the change of
parameters in Lemma~\ref{p3:ribbon}.

\subsection{Sites and the ribbon operators}\label{preI:sites}

We recall the ribbon operators of \cite[\S2.2]{ZPart}
in the notation used for the two weight variables.

For a partition \(\rho\), occupy the integer sites \(\rho_i-i\), \(i\ge1\),
padding with zero parts. The vacuum occupies the negative integers. Finite
changes preserving the number of particles in the changed region correspond
bijectively to partitions, by sorting the occupied sites \(x_i\) decreasingly
and taking parts \(x_i+i\). Use separate copies of \(\ZZ\) for \(X,Y\), with
joint vacuum \(\vac\). Equivalently the charge,
the number of occupied nonnegative sites minus the number
of vacant negative sites, is zero on each copy. The energy is the total number of boxes. Regard
configurations as an orthonormal basis, with the bilinear pairing for formal
coefficients.

Let \(e^Z_{y x}\), \(Z=X,Y\), move an occupied site \(x\) to a vacant \(y\) on
that copy with sign \((-1)^h\), where \(h\) counts occupied sites strictly
between the two. A forbidden move is zero and \(e^Z_{xx}\) is the occupancy
indicator.
An upward move \(x\to x+d=y\) adds a ribbon of length \(d\), height \(h\) and
largest content \(y\). Indeed if the moving particle rises from index \(i\) to
\(k\), the new row \(k\) has length \(y+k\) and rows \(k+1\le l\le i\) have
lengths \(\rho_{l-1}+1\). Consecutive added intervals meet in just one column,
which also recovers the move from any ribbon.

The following calculation is the two-component version of the
infinite-wedge commutator of Okounkov and Pandharipande
\cite[\S2.2]{OP}. We include the site computation to fix the
vacuum term and the two signs. With these conventions
\begin{equation}\label{p3:sitecomm}
 [e^Z_{yx},e^{Z'}_{ab}]
   =\mathbf1_{Z=Z'}\bigl(\mathbf1_{x=a} e^Z_{yb}
                           -\mathbf1_{y=b} e^Z_{ax}\bigr).
\end{equation}
Indeed, restrict to a finite interval containing these sites and
identify a set of particles there with the exterior product of
their coordinate vectors in decreasing order. Replacement in
each exterior factor is the induced Lie algebra action of a matrix
unit. In the commutator all replacements on distinct factors cancel.

Put \((\sigma_X,\sigma_Y)=(1,-1)\) and \((\epsilon_X,\epsilon_Y)=(\delta,0)\).
For a partition \(\lambda\)
start at \(\vac\) and process its parts in increasing order. If the sum
already used is \(m\), apply
the operator of \cite[(4.1)]{ZClass} and \cite[(2.4)]{ZPart},
\begin{equation}\label{p3:up}
 R_d(m;u)=\sum_{Z,x}\sigma_Z u^{m+x+d+\epsilon_Z}e^Z_{x+d,x}.
\end{equation}
Write \(F_\lambda(u)\) for the final vector, \(F_\lambda(C;u)\) for its entry
at configuration \(C\). Each input has finitely many allowed moves. The
exponent is nonnegative because the height of a diagram before the new ribbon
is at most \(m\) and the northeast box lies in row at most \(m+1\).

Write \(u=v^2\). Here \(v\) denotes a square root. For nonzero \(k\in\ZZ\) and \(l\in\ZZ\) put
\[
 A_k(l)=\sum_{Z,x}\eta_Z^l v^{l(2x+k+1)} e^Z_{x+k,x},
 \qquad \eta_X=v^\delta,\quad \eta_Y=-v^{-\delta}.
\]
Then \(R_d(m;u)=v^{2m+d-1+\delta}A_d(1)\). For \(k=0\), \(l>0\) and real
\(v>1\), sum the occupied negative tail geometrically. With
\([j]_v=v^j-v^{-j}\) one obtains
\begin{equation}\label{p3:vacrules}
 A_0(l)\vac=H_l^\delta\vac,\qquad
 H_l^\delta=\frac{v^{\delta l}+(-1)^l v^{-\delta l}}{[l]_v}.
\end{equation}
We use the commutator of \cite[(2.8)]{ZPart} for nonzero input shifts
\begin{equation}\label{p3:torus}
 [A_k(l),A_b(j)]=[lb-jk]_v A_{k+b}(l+j)
 \quad\text{if } k+b\ne0\ \text{or } l+j>0 .
\end{equation}
For the second case with zero net shift take \(v>1\). Indeed in
\eqref{p3:sitecomm} the weights of the two contributions relative to that of the
net shift are \(v^{lb-jk}\) and \(v^{-lb+jk}\). For a nonzero net shift all
active moves are interior on a sufficiently large interval. For zero shift the
finitely many omitted lower boundary terms tend to zero because \(l+j>0\), and
the upper boundary is vacant.

Put \(X_d=A_d(1)\) and \(Y_d=A_{-d}(-1)\), regarded as Laurent
polynomial operators between finite-dimensional spaces of fixed
energy. At \(|v|=1\) they are Hermitian adjoints. The product of
the coefficients on any pair of mutually reverse moves is one.
The matrix-unit relation \eqref{p3:sitecomm} therefore gives
\[
 [Y_d,X_d]=\sum_{Z,x}(e^Z_{xx}-e^Z_{x+d,x+d})=2d\,\mathrm{Id}.
\]
The differences telescope separately on the two copies of
\(\ZZ\) by the filled and empty tails. One can first truncate both
sums of moves to edges in the same finite interval and enlarge it
until every move active in the two products is included. No
zero-shift series is evaluated on the unit circle.

We will use the normal-ordering identity in the proof of
\cite[Lemma~4.1, (4.1)]{ZPart}. On the unit circle, for
every fixed-energy vector \(f\), commuting \(m\) lowering operators past
\(m\) raising operators yields
\begin{equation}\label{p3:normformula}
 \|X_d^m f\|^2
   =\sum_{j=0}^m\binom mj^2(m-j)!(2d)^{m-j}\|Y_d^j f\|^2 .
\end{equation}
For the term leaving \(j\) letters of each kind one selects the
other \(m-j\) letters on each side and pairs them bijectively.
Each pairing occurs once, as seen by moving the rightmost lowering
operator first.

We also use the diagonal commutator calculation behind
\cite[(4.3)]{ZPart}. A move and its transpose on one edge
contribute the occupancy difference of its endpoints, times
the square of its coefficient. In the commutator for all
edges of one length, distinct edges cancel by
\eqref{p3:sitecomm}. Thus the quadratic form of the
commutator can be evaluated one configuration at a time.

\subsection{The positive trace in split type}\label{preI:positive}

For \(w\) minimal in its class the trace \(N_w(u)\) of
\(h\mapsto T_whT_{w^{-1}}\) depends only on the class
\cite[\S3]{LusProblems}. We call a nonidentity class
positive if \(N_w\in\mathbb N[u]\), with \(0\in\mathbb N\).
On a matrix algebra the trace of \(h\mapsto AhB\) is
\(\operatorname{Tr}(A)\operatorname{Tr}(B)\). Thus one
can use the product of the two Hecke characters on each
simple summand \cite[\S1(a)]{LusPos}.
A Coxeter element is a product using every simple reflection
once. Its Deligne--Lusztig variety in split type has disjoint
cohomology \cite{LusCox}.

For clarity we list the facts about positive classes used in
Section~\ref{mag:section}. All statements in the list refer
to the split group. A positive partition means the negative
cycle partition of a positive class. In type \(D\) it is
understood that the number of cycles is even and the rank
is at least four.
\begin{itemize}
\item For an irreducible Weyl group every nonidentity positive
class is elliptic \cite[Theorem~1.1(A)]{ZClass}.
\item A negative list is positive if each distinct part exceeds
the sum of its strictly smaller parts counted with multiplicity
\cite[Proposition~4.2]{ZPart}.
For a triple \(a\ge b\ge c>0\) in types \(B,C\), positivity
holds precisely for \(a-b\) even or \(a>b+c\)
\cite[Theorem~1.1(A)]{ZPart}.
\item A submultiset specifies the multiplicity selected at
each distinct size. When distinct submultisets have distinct
sums, multiplying all parts by any sufficiently large even
integer yields a positive partition. The threshold can be
chosen in terms of the number of parts only
\cite[Theorem~1.1(B), first assertion]{ZPart}.
More generally, for a fixed number of parts of common
parity, positivity holds if the minimum absolute difference
between the sums of two distinct submultisets is sufficiently
large \cite[Theorem~5.5]{ZPart}.
\end{itemize}

\section{A test for disjointness on ordinary flags}\label{flag:section}

Write \(Z=\mathcal B\), \(N=\dim Z\),
\(O_y=\{(A,B):\operatorname{pos}(A,B)=y\}\) and
\(C_y(A)=\{B:(A,B)\in O_y\}\). We use a flag as a subscript
on \(G\) to denote its stabilizer. Thus \(G_A\) is a Borel subgroup.
We work over the algebraic closure, forget Weil structures and
suppress constant Tate twists. Equivariant kernels and their
equivariant maps are taken in \(D^b_G(Z^2,K)\). Unless indicated
otherwise, Hom complexes are derived in the ordinary constructible
category after forgetting equivariance.
For a sheaf on a flag product, arguments in parentheses denote
pullback by the indicated coordinate map.

\begin{theorem}[Two inequalities]\label{flag:two}
Fix \(w\in W\). Assume that for every \(x\in W\)
\begin{equation}\label{flag:order}
 xw\le w\theta(x),\qquad \theta(x)w^{-1}\le w^{-1}x
       \quad\Longrightarrow\quad xw=w\theta(x).
\end{equation}
Then no irreducible \(\Gamma\)-representation occurs in two different
degrees of \(H_c^\bullet(X(w),K)\).
\end{theorem}

The test comes from the support argument of
Eteve \cite[Lemmas~3.3.1, 3.3.6--3.3.8 and proof of Theorem~3.4.1]{Eteve}.
Condition \eqref{flag:order} is \cite[(32.2)]{BZhang}.
The vanishing asserted in Lemma~32.3 there for the full
cover implies this theorem by passing to characteristic
zero and then to the torus invariants, as explained in
Section~\ref{preI:braid}. It also occurs in
\cite[(27.3) in Lemma~27.1]{BZhang} for the empty parabolic
type, \(a'=b=1\), \(c=w\theta\), \(z=x\), after inverting
the second comparison. We give an independent argument
with constant coefficients.
The calculation will also identify the degree-zero maps on each
stratum, which we need to construct a basis of operators.

\subsection{Pullback along a connected torsor}

For an acyclic complex we take the first nonzero degree to be
\(+\infty\).

\begin{lemma}\label{flag:torsor}
Let \(f:P\to S\) be a right torsor under a smooth connected
algebraic group \(H\). Let a finite group \(\Pi\) act on the torsor
and its base, commuting with the right action of \(H\).
For any bounded constructible \(\Pi\)-equivariant complex \(J\) on \(S\),
the pullback
\[
 R\Gamma(S,J)^\Pi\longrightarrow R\Gamma(P,f^*J)^\Pi
\]
preserves the first nonzero degree and induces an isomorphism
in that degree. This applies to \(J=R\mathcal{H}om(J_1,J_2)\),
with \(f^*J=R\mathcal{H}om(f^*J_1,f^*J_2)\).
\end{lemma}

\begin{proof}
The natural map \(J\otimes Rf_*K\to Rf_*f^*J\) is an
isomorphism. This can be checked on an \'etale trivialization,
where it follows from K\"unneth for the product projection,
or by dualizing the compactly supported formula.
The sheaf \(R^b f_*K\) is constant with fibre \(H^b(H,K)\).
Indeed two trivializations differ by left translations, which act
trivially on this cohomology. By K\"unneth the restriction of the
multiplication map in cohomology to \(\{h\}\times H\) is independent
of \(h\), since \(H\) is connected. The same argument gives the
trivial action on the fibre for every torsor automorphism.
Filtering \(Rf_*K\) by truncations and taking exact invariants gives
\[
 E_2^{a,b}=H^a(S,J)^\Pi\otimes H^b(H,K)
 \quad\Longrightarrow\quad H^{a+b}(P,f^*J)^\Pi .
\]
If \(a_0\) is the first nonzero degree on the base, the only term
of total degree \(a_0\) is \((a_0,0)\). It has no incoming or
outgoing differential. Its edge is the pullback, since the unit
\(K\to Rf_*K\) identifies \(K\) with \(R^0f_*K\). When the base
complex of invariants is acyclic the entire page vanishes.
For internal Hom use \(R\mathcal{H}om(J_1,J_2)=
\mathbb D(J_1\otimes\mathbb D J_2)\). The shifts and twists
from smooth pullback through the two dualities cancel.
\end{proof}

\subsection{Support and multiplicity for convolutions}

Keep the standard and costandard kernels \(D_y,E_y\)
of Section~\ref{preI:braid}.
Write \(M_A=M(A,-)\) for the restriction of a kernel to a fixed
first flag, and \(D_{A,y},E_{A,y}\) for the restrictions of these
two kernels. Products are in the order of the steps, with
\[
 ML=R p_{13!}(p_{12}^*M\otimes p_{23}^*L)
\]
on \(Z^3\). The same notation applies with a fixed first flag.
The unit \(\mathbf 1\) is \(K\) on the diagonal, extended by zero.
These conventions remove the common shift \(N\) from the kernels
in \cite[\S1.1]{BDR}.

For \(G\)-equivariant kernels the duality
\(M\mapsto\mathbb D_{Z^2}M[-2N]\) preserves products and exchanges
\(D_y\) with \(E_y\). Indeed, \(p_{13}\) is proper and locally
over the middle flag the two pulled-back kernels are in separate
variables. A section of \(G\to Z\) on a translate of the big cell
gives this product description by simultaneous translation.
K\"unneth for duality then gives the assertion, with the shift
\(-2N\) accounting for the common variable. Likewise restriction
at a first flag turns this normalized duality into \(\mathbb D_Z\).

Length-additive products of standards give the standard for the
product, by uniqueness and regularity of the intermediate flags.
Duality gives the costandard assertion. Also \(D_sE_s=\mathbf 1\)
for a simple reflection \(s\). Both endpoints must lie in a common
\(s\)-panel. For distinct endpoints the unshifted integral is
\(R\Gamma_c(\mathbb A^1,Rj_*K_{\mathbb A^1\setminus\{0\}})\).
It vanishes by duality, since restriction from the affine line to
zero induces an isomorphism on ordinary cohomology. For equal
endpoints the integral is \(R\Gamma_c(\mathbb A^1,K)\) and the
two shifts compensate. Transposition gives \(E_sD_s=\mathbf 1\).
In particular \(D_y^{-1}=E_{y^{-1}}\), and convolution by any of
these kernels on either side is an equivalence.

A filtration below is a sequence of distinguished triangles.
\begin{lemma}\label{flag:supp}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item On a fixed first-flag fibre \(D_aD_b\) is filtered by
shifts of \(D_z\) for \(z\ge ab\). The term \(D_{ab}\) occurs once,
unshifted. The dual assertion holds for \(E_aE_b\) with the same
order bound and costandard terms.
\item \(D_a E_b\) and \(E_a D_b\) are supported in
\(\overline O_{ab}\). On a fixed first-flag fibre they have
filtrations by shifts of \(D_z\) for \(z\le ab\). The term
\(D_{ab}\) again occurs once, unshifted.
\item If
\[
 \mathcal V_x=R\operatorname{Hom}_Z
       (D_{B,x}D_w,D_{B,w}E_{\theta(x)})
\]
is nonzero, both inequalities on the left of \eqref{flag:order}
hold. If \(xw=w\theta(x)\), then \(\mathcal V_x\simeq K[0]\).
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), suppose that a triangle of flags has successive positions
\(a,b\) and total position \(z\). Starting at the middle flag, go
to the last flag and return to the first by a reduced gallery of
type \(z^{-1}\). At each return step the position from the middle
flag either stays unchanged or is multiplied on the right by the
letter of the step. Hence \(a^{-1}=b t\) with \(t\le z^{-1}\)
by the subword criterion. This gives \(ab\le z\).
On each cell the restriction of a \(G\)-equivariant kernel at the
fixed first flag is a constant complex, since the action of the
flag stabilizer on the cell admits a section in root coordinates.
Successive extension by zero from the cells gives the filtration.

For \(z=ab\) the fibre over \((B,\dot zB)\), taking \(B\) here
to be the base flag, is affine of dimension
\(k=(\ell(a)+\ell(b)-\ell(z))/2\). To see this put
\(U_y=U\cap{}^{\dot y}U^-\), where \(U^-\) is the opposite
unipotent radical. The intermediate and final flags have the form
\(u\dot aB\) and \(u\dot a u'\dot bB\), respectively, with
\(u\in U_a,\ u'\in U_b\). For the indicated endpoint we require
\[
 (\dot a^{-1}u\dot a)u'\in{}^{\dot b}B .
\]
The first factor is in \(U^-\). In the big cell \(U^-TU\),
the Borel \({}^{\dot b}B\) factors into its negative root groups,
the torus and its positive root groups, in that order.
Uniqueness of the factors gives \(u'\in U\cap{}^{\dot b}U\),
so \(u'=1\). The remaining condition is
\(u\in U_a\cap{}^{\dot z}U\). Its free coordinates correspond to
positive roots \(\alpha\) with \(a^{-1}\alpha<0\) and
\(z^{-1}\alpha>0\). These are precisely the hyperplanes crossed
twice on the two successive shortest galleries from \(1\) to
\(a\) and from \(a\) to \(z\). Thus there are \(k\) of them.
The stalk shift is \(\ell(a)+\ell(b)-2k=\ell(z)\).
Duality now proves the costandard assertion.

For (b) write \(c=b^{-1}\), so \(D_a E_b=D_aD_c^{-1}\).
We show that this fraction is a product of \(D_s^{\pm1}\) along
a reduced expression of \(ac^{-1}\). The two kinds of fractions
can be interchanged using the longest element \(w_0\), since
length-additive factorizations of \(w_0\) give
\[
 D_aD_c^{-1}=D_{w_0a^{-1}}^{-1}D_{w_0c^{-1}},
 \qquad
 D_u^{-1}D_v=D_{u^{-1}w_0}D_{v^{-1}w_0}^{-1}.
\]
Choose any left descent \(s\) of \(ac^{-1}\). If \(s\) is a left
descent of \(a\), remove \(D_s\) on the left of the original
fraction. Otherwise \(s\) is a right descent of \(w_0a^{-1}\),
so we can remove \(D_s^{-1}\) on the left of the other fraction.
In both cases the remaining fraction projects to \(sac^{-1}\).
Induction ends with the identity at length zero. The same argument
covers \(E_aD_b\) by the second displayed identity.
Each signed simple kernel is supported on the closed panel and
restricts to \(K[1]\) on the moving step. The subword criterion
bounds the total position by \(ab\). To attain \(ab\) all steps
must move, and the reduced gallery is unique. Hence the restriction
to \(O_{ab}\) is \(K[\ell(ab)]\). Stratifying gives (b).

For (c), a map of any degree from a standard to a standard on
one fibre can occur only when the source index is at most the
target index, by extraordinary restriction to the source cell.
Parts (a) and (b) therefore give \(xw\le w\theta(x)\). If equality
holds, only the two unshifted extremal terms can contribute.
Their Hom complex is the ordinary cohomology of an affine cell,
which proves the equality assertion.

To obtain the other inequality we can test nonvanishing on
kernels before fixing the first flag. In fact
\[
 G\times Z\longrightarrow Z^2,\qquad (h,C)\longmapsto(hB,hC)
\]
is a \(G_B\)-torsor, with right action
\((h,C)\cdot b=(hb,b^{-1}C)\). Pulling back an equivariant kernel
gives the pullback of its first-flag fibre from \(Z\).
Lemma~\ref{flag:torsor} and K\"unneth show that the ordinary
Hom complex of two such kernels vanishes exactly when the one
on the fibre vanishes.
Multiply both kernels in (c) on the left and on the right by
\(E_{w^{-1}}\), then test again on the fibre. We obtain nonvanishing of
\[
 R\operatorname{Hom}_Z
  (E_{B,w^{-1}}D_x,E_{B,\theta(x)}E_{w^{-1}}).
\]
The standards in the source have indices at most \(w^{-1}x\),
and the costandards in the target have indices at least
\(\theta(x)w^{-1}\). A standard maps to a costandard only at
an equal index, by adjunction for ordinary restriction to the
target cell. This proves \(\theta(x)w^{-1}\le w^{-1}x\).
\end{proof}

\subsection{Correspondences with prescribed support}

Put \(\iota(A)=(A,FA)\) and
\(\mathcal T(L)=R\Gamma(Z,\iota^*L)\). In particular
\(\mathcal T(D_w)=R\Gamma_c(X(w),K)[\ell(w)]\).
For \(G\)-equivariant kernels \(L,L'\) write \(J=\iota^*L\),
\(J'=\iota^*L'\). For a \(\Gamma\)-stable locally closed
\(Y\subseteq Z^2\) let \(p_1,p_2\) be the projections on \(Y\)
and set
\[
 \mathcal E(Y)=R\operatorname{Hom}_{Y}(p_1^*J,p_2^!J')^\Gamma .
\]
Since \(Z\) is proper, adjunction for \(p_2\) on \(Z^2\) and
K\"unneth give
\begin{equation}\label{flag:ends}
 \mathcal E(Z^2)\simeq
 R\operatorname{Hom}_\Gamma(\mathcal T(L),\mathcal T(L')) .
\end{equation}
For a closed subset \(Y_0\) of \(Y\) stable under \(\Gamma\),
localization on the target and adjunction give a triangle
\begin{equation}\label{flag:triangle}
 \mathcal E(Y_0)\longrightarrow\mathcal E(Y)
 \longrightarrow\mathcal E(Y\setminus Y_0)\longrightarrow
 \mathcal E(Y_0)[1].
\end{equation}
In particular, a correspondence represented through a complex
\(Q\) supported on a closed \(Y_0\subseteq Z^2\) has a class
on \(Y_0\). Indeed, writing \(Q=i_*Q_0\) for its closed inclusion,
the two maps \(p_1^*J\to Q\to p_2^!J'\) give
\(p_1^*J\to Q_0\to p_2^!J'\) on \(Y_0\) by the two adjunctions
for \(i\). The target here uses extraordinary restriction.

Take
\[
 S_x=\{(A,B):\operatorname{pos}(B,A)=x\}=O_{x^{-1}},
 \qquad d=\ell(x),\qquad t=\theta(x)^{-1}.
\]
We regard \(A\) as the input and \(B\) as the output.
The second projection on \(S_x\) is smooth of relative dimension
\(d\), so the corresponding piece of \eqref{flag:triangle} is
\begin{equation}\label{flag:strata}
 \mathcal E(S_x)=
 R\operatorname{Hom}_{S_x}(p_1^*J,p_2^*J'[2d])^\Gamma .
\end{equation}

\begin{lemma}\label{flag:edge}
The complex \(\mathcal E(S_x)\) has the same first nonzero degree as
\[
 \mathcal H_x=
 R\operatorname{Hom}_Z(D_{B,x}L D_t,L'_B)
 \simeq R\operatorname{Hom}_Z(D_{B,x}L,L'_B E_{\theta(x)}).
\]
If this degree is nonnegative, a fixed pair \((A,B)\in S_x\)
gives a natural identification of their degree-zero cohomology.

More precisely, let \(\beta:D_x L D_t\to L'\) be an equivariant
map. On
\[
 V_x=\{(B,A,C,D):(B,A)\in O_x,\ (C,D)\in O_t\}
\]
let \(\widetilde\beta:L(A,C)\to L'(B,D)[2d]\) be its adjoint for
the projection to \((B,D)\). Then the class of \(\beta_B\)
in \(H^0\mathcal H_x\) corresponds to the pullback of
\(\widetilde\beta\) by
\begin{equation}\label{flag:graph}
 S_x\longrightarrow V_x,\qquad (A,B)\longmapsto (B,A,FA,FB).
\end{equation}
\end{lemma}

\begin{proof}
Fix \((A,B)\in S_x\). Consider the maps
\[
 S_x \xleftarrow{\ a\mapsto(aA,aB)\ } G
 \xrightarrow{\ \mathcal L\ }G
 \xrightarrow{\ g\mapsto(gFA,gFB)\ } O_t,
 \qquad \mathcal L(a)=a^{-1}F(a).
\]
The outer maps are smooth torsors with connected structure groups.
Indeed each stabilizer is the intersection of two Borels, a common
maximal torus times the product of the common positive root groups.
On the first copy of \(G\), the left action of \(\Gamma\)
commutes with the right action of the stabilizer. Pullback along
the first torsor therefore preserves the first nonzero degree
and its cohomology in \eqref{flag:strata} by
Lemma~\ref{flag:torsor}. Equivariance identifies the two pulled-back
complexes, before the shift, with
\[
 L(A,\mathcal L(a)FA),\qquad L'(B,\mathcal L(a)FB).
\]
These identifications respect the descent data for the left
\(\Gamma\)-action, since \(F(\gamma)=\gamma\).
The Lang--Steinberg theorem gives surjectivity of \(\mathcal L\)
\cite[\S2.1]{BDR}. The map is \'etale since \(dF=0\), and two
points have the same image precisely when they differ by left
translation by \(\Gamma\). Thus it is a finite \'etale
\(\Gamma\)-torsor. Taking invariants identifies the Hom on the first
copy of \(G\) with the ordinary Hom on the second, by finite \'etale
descent and averaging. The latter Hom is obtained by pullback from
\begin{equation}\label{flag:fiber}
 R\operatorname{Hom}_{O_t}\bigl(L(A,C),L'(B,D)[2d]\bigr)
\end{equation}
along the last torsor, where \((C,D)\) varies in \(O_t\).
Lemma~\ref{flag:torsor} applies again, this time without invariants.
Both comparisons use pullback and are isomorphisms on the lowest
cohomology group.

Now let \(A\) vary in \(C_x(B)\), with \(B\) still fixed.
Restriction to the chosen \(A\) identifies the corresponding Hom
on \(C_x(B)\times O_t\) with \eqref{flag:fiber}. In fact a section
of the \(G_B\)-action taking the chosen \(A\) to the variable flag
trivializes both complexes by simultaneous translation of \(C,D\).
The extra factor then contributes \(R\Gamma(C_x(B),K)=K\).
The projection \(r:C_x(B)\times O_t\to Z\) to \(D\) is smooth
of relative dimension \(2d\). We have
\[
 Rr_!L(A,C)=D_{B,x}L D_t[-2d],\qquad
 L'(B,D)[2d]=r^!(L'_B[-2d]).
\]
The two unshifted steps \(x,t\) account for the first shift.
Adjunction gives \(\mathcal H_x\), and cancelling \(D_t\) gives
its second description.

The same adjunction with \(B\) variable gives
\(\widetilde\beta\), since the projection
\(V_x\to Z^2_{B,D}\) is smooth of relative dimension \(2d\).
It commutes with restriction to \(B\) by base change for
compact supports and the smooth trace. On pulling back
\eqref{flag:graph} to the first copy of \(G\), translation by
\(a^{-1}\) turns its tuple into
\((B,A,\mathcal L(a)FA,\mathcal L(a)FB)\).
This is exactly the pullback through the last two maps of the
restriction of \(\widetilde\beta\) to the fixed \(B,A\).
Thus the two degree-zero classes agree after pullback to the
common Hom complex. This proves the assertion on \(H^0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{flag:two}]
Take \(L=L'=D_w\). Then \(\mathcal H_x=\mathcal V_x\) by
cancellation. Lemmas~\ref{flag:supp} and~\ref{flag:edge} and the
hypothesis \eqref{flag:order} give
\begin{equation}\label{flag:graded}
 H^{<0}\mathcal E(S_x)=0,\qquad
 \dim H^0\mathcal E(S_x)=
 \begin{cases}
  1&\text{if }xw=w\theta(x),\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}
Order the strata by any linear extension of Bruhat order, with
lower ideals first. Initial unions are closed, so
\eqref{flag:triangle} gives \(H^{<0}\mathcal E(Z^2)=0\).
By \eqref{flag:ends} and semisimplicity of \(K\Gamma\), the group
in degree \(-r\) of this complex is
\[
 \bigoplus_i\operatorname{Hom}_\Gamma
       (H_c^{i+r}(X(w),K),H_c^i(X(w),K)).
\]
Its vanishing for all \(r>0\) proves the theorem.
\end{proof}

\section{A choice of minimal representative and the two Bruhat inequalities}
\label{ord:section}

We give a representative for which the two inequalities can be tested one
cycle length at a time.  We order the coordinates within each set of
equal lengths using a common system of phases and the argument of
\cite[Lemmas 3.1.11 and 3.2.5, through equation (2)]{Eteve}.  We then
analyze the resulting double coset by signed permutations.  This last step
will also account for the equality case in type \(D\).

\subsection{Conventions for the two sign cosets}
\label{ord:conventions}

Write \(\widehat W_n\) for the signed permutations of the standard basis
of \(\mathbb R^n\).  If \(y e_i=\eta_i e_{\pi(i)}\), put
\(\operatorname{par}(y)=\prod_i\eta_i\).  We use
\(\delta=1\) in types \(B,C\) and \(\delta=0\) in type \(D\).
Take the positive roots
\[
 \Phi_\delta^+=\{e_j-e_i,e_j+e_i:1\le i<j\le n\}
 \ \cup\
 \begin{cases}
   \{e_i:1\le i\le n\},&\delta=1,\\
   \varnothing,&\delta=0.
 \end{cases}
\]
Here we have rescaled the coordinate roots of type \(C\).
The Weyl group \(W\) is \(\widehat W_n\) for \(\delta=1\) and
\(\ker(\operatorname{par})\) for \(\delta=0\).  Write \(t\) for the
sign change at the first coordinate.  In type \(D\), \(t\) permutes the
positive roots.  In that type, for \(p\in\{0,1\}\) give \(Wt^p\) the Bruhat order
and length transported from \(W\) by right multiplication by \(t^p\).
Left multiplication by \(t^p\) gives the same conventions, since
conjugation by \(t\) is a diagram automorphism.  There is no comparison
between the two cosets.  We denote the resulting order and length by
\(\le_\delta\) and \(\ell_\delta\), using ordinary Bruhat order and
length for \(\delta=1\).

In these conventions \(\ell_\delta(y)\) counts positive roots sent to
negative roots.  An increasing Bruhat chain can be taken to consist of
steps
\begin{equation}\label{ord:step}
 y\longmapsto s_\alpha y,\qquad
 \alpha\in\Phi_\delta^+,\qquad y^{-1}\alpha\in\Phi_\delta^+ .
\end{equation}
Conversely each such step increases Bruhat order.  Indeed these are the
usual inversion and reflection descriptions of Coxeter length and strong
Bruhat order, and right multiplication by \(t\) in type \(D\) preserves
the root sign test in \eqref{ord:step}.  For the sign test directly,
count inversions of \(y^{-1}\).  Among the positive roots sent to negative
roots by \(s_\alpha\), the roots other than \(\alpha\) come in pairs
\(\beta,-s_\alpha\beta\) with sum a positive multiple of \(\alpha\).
If \(y^{-1}\alpha\) is positive, at most one member of each pair has
negative image under \(y^{-1}\).  Replacing \(y^{-1}\) by
\(y^{-1}s_\alpha\) thus weakly increases the count on each pair and
strictly increases it on \(\alpha\).  The remaining positive roots are
permuted by \(s_\alpha\).  The opposite sign gives the reverse comparison.
These conventions include the root systems on any initial set of
coordinates.  In rank zero the group is trivial, and in type \(D\)
on one coordinate there are no roots and each coset is a singleton.

Let \(\epsilon=0\) in the split case and \(\epsilon=1\) for the ordinary
graph twist of type \(D\).  Thus \(\theta(x)=t^\epsilon x t^\epsilon\).
We work with \(g=w t^\epsilon\), so twisted conjugation of \(w\)
corresponds to conjugation of \(g\) by \(W\).  A signed cycle of length
\(a\) with sign product \(\eta\) has characteristic polynomial
\(X^a-\eta\).  Hence ellipticity is equivalent to all cycles being
negative.  Their lengths determine a single signed conjugacy class,
since a diagonal change of signs moves all the negative signs of a
cycle to its closing edge.  In type \(D\) the number of cycles is
congruent to \(\epsilon\) modulo two.  Each nonempty such class is also
a single \(W\)-orbit, since the signed action on any one cycle, extended
by the identity, centralizes \(g\) and has odd sign parity.

\subsection{Ordering a block by angles}
\label{ord:angles}

For the single block construction with independent phases
compare the proof of \cite[Lemma~30.14]{BZhang}. We will
combine blocks in order of increasing length.

Let \(u_b\) be the multiplicity of \(b\) among the negative cycle
lengths.  Put
\[
 M(b)=\sum_{a<b}a u_a,\qquad k(b)=\sum_{a<b}u_a .
\]
Use the interval of \(b u_b\) coordinates immediately after \(M(b)\)
for the cycles of length \(b\).  Within this interval write \(u=u_b\),
\(h=\pi/b\), and choose
\[
 0<\phi_1<\cdots<\phi_u<h/2 .
\]
Label the coordinates by \((j,c)\), \(0\le j<b\), \(1\le c\le u\),
in order of increasing
\begin{equation}\label{ord:sines}
 v_{j,c}=\sin(\phi_c+jh).
\end{equation}
All entries are positive and distinct.  Indeed, equality of two
different entries would require the corresponding angles to sum to
\(\pi\), whereas \(0<\phi_c+\phi_{c'}<h\).  With this labeling define
\begin{equation}\label{ord:choice}
 g e_{j,c}=
 \begin{cases}
 e_{j+1,c},&j<b-1,\\
 -e_{0,c},&j=b-1.
 \end{cases}
\end{equation}
The formula applies independently in every block, including \(b=1\).
On this block the vector \(v(s)\) with coordinates
\(\sin(\phi_c+jh-s)\) satisfies
\begin{equation}\label{ord:rotate}
 v(s+h)=g v(s),\qquad
 (g+g^{-1})v(0)=2\cos(h)\,v(0).
\end{equation}
The negative sign at the closing edge follows from
\(\sin(z+\pi)=-\sin z\).

The numerical minimum is the special case of
\cite[Lemmas~3.2--3.3]{HartRowley} recalled in
Section~\ref{preI:signed}. We check its attainment in
our angular order.

\begin{lemma}\label{ord:minimum}
For cycle lengths \(\lambda_1\ge\cdots\ge\lambda_r>0\), the element
\(g\) in \eqref{ord:choice} has minimum length in its class, given by
\[
 \ell_\delta(g)=
 \sum_{i=1}^r(2i-1)\lambda_i-(1-\delta)r
 =\sum_{b:u_b>0}
 \bigl(bu_b^2-(1-\delta)u_b+2M(b)u_b\bigr).
\]
In particular \(w=g t^\epsilon\) is minimal in its twisted class.
\end{lemma}

\begin{proof}
Consider any element \(y e_i=\eta_i e_{\pi(i)}\) in the signed class.
For two distinct indices, the pair of roots supported on them
contributes one inversion if their absolute order is reversed.
If the order is preserved, the contribution is two or zero according
as the sign on the larger index is negative or positive.  Both facts
follow by looking at the coefficient of the larger output coordinate.
By the two inversion bounds of
\cite[Lemmas~3.2--3.3]{HartRowley} the lower bound is
\(n-r+2\sum_i(i-1)\lambda_i+\delta r\).
Each pair of cycles contributes twice the smaller length
in this expression. Collecting the pairs of equal length
and those from different blocks gives the second expression.

To check attainment, we use the angular length argument of
\cite[Lemma~2.1 and Proposition~2.2]{HN}. Fix the block \(b^u\) of \eqref{ord:choice}.
For each of its reflecting hyperplanes the value of a defining
linear form on \(v(s)\) is a sinusoid, nonzero at \(s=0\) by
\eqref{ord:sines}.  It has exactly one simple zero on \(0<s<\pi\).
No zero occurs at a multiple of \(h\), since \(v(lh)=g^l v(0)\)
is regular on the block for every integer \(l\).  The \(b\) intervals
of length \(h\) have the same number of crossings, counted separately
for each hyperplane, by \eqref{ord:rotate}.  On the first interval the
crossings count exactly the hyperplanes separating the dominant point
\(v(0)\) from \(g v(0)\).  Thus the internal length is
\[
 \frac{bu(bu-1)+\delta bu}{b}=bu^2-(1-\delta)u .
\]
For a pair formed by a block coordinate and a smaller-block coordinate
the absolute order is preserved.  Exactly \(u\) block coordinates
carry a negative sign, giving \(2M(b)u\) mixed inversions.  This
attains the lower bound.
\end{proof}

\begin{example}
In \(B_4\) take two cycles of length two. With
\(0<\phi_1<\phi_2<\pi/4\), the ordered vector and the
images of the four basis vectors are
\[
   (\sin\phi_1,\sin\phi_2,\cos\phi_2,\cos\phi_1),
       \qquad (e_4,e_3,-e_2,-e_1).
\]
The absolute values reverse order, contributing six
inversions, and there are two negative signs. Thus the
length is eight. The cycles are nested in the ordered
coordinates and the two pairs of entries rotate by the
same angle. The upper arrows have sign \(+1\) and the
return arrows have sign \(-1\).
\begin{center}
\begin{tikzpicture}[x=1.25cm,y=0.8cm,>=stealth]
\foreach \j in {1,...,4}
  \node[circle,draw,inner sep=2pt,font=\small] (p\j) at (\j,0) {\(\j\)};
\foreach \a/\b/\h in {1/4/1.45,2/3/0.60}{
 \draw[->,semithick,ink] (p\a.north) .. controls + (0,\h) and + (0,\h) .. node[above] {\(\scriptstyle+\)} (p\b.north);
 \draw[->,semithick,dashed] (p\b.south) .. controls + (0,-\h) and + (0,-\h) .. node[below] {\(\scriptstyle-\)} (p\a.south);
}
\end{tikzpicture}
\end{center}
\end{example}

\subsection{The two inequalities}
\label{ord:argument}

\begin{theorem}\label{ord:rigidity}
Suppose that for every occurring length \(b\) one has
\begin{equation}\label{ord:separation}
 b>M(b)
 \quad\text{or}\quad
 \bigl(\delta=0,\ b=M(b),\ k(b)\text{ even}\bigr).
\end{equation}
For the representative \(g\) of \eqref{ord:choice} and every
\(x\in\widehat W_n\),
\begin{equation}\label{ord:pair}
 xg\le_\delta gx,\qquad xg^{-1}\le_\delta g^{-1}x
 \quad\Longrightarrow\quad xg=gx .
\end{equation}
In type \(D\) the assertion allows either sign parity for \(g\)
and independently either sign parity for \(x\).
\end{theorem}

\begin{proof}
We induct on the number of distinct lengths, with the empty set of
coordinates as the base case.  Let \(b\) be the largest length and
put \(m=M(b)\).  Write \(I\) for the span of the first \(m\) basis
vectors and \(E=I^\perp\) for the outer block.  Denote by \(W_I\)
the group generated by the reflections in roots supported on \(I\).
It acts trivially on \(E\), and in type \(D\) its sign product on
\(I\) is \(+1\).

Extend the vector \(v(0)\) of \eqref{ord:sines} for the outer block
by zero on \(I\), and call it \(v\).  It is dominant.  A positive
root is orthogonal to \(v\) exactly when it is supported on \(I\).
By \eqref{ord:rotate} we have
\((g+g^{-1})v=2\cos(\pi/b)v\).

For a step \eqref{ord:step} the decrease in the function
\(f(y)=\langle yv,v\rangle\) is
\begin{equation}\label{ord:loss}
 f(y)-f(s_\alpha y)=
 \frac{2\langle v,\alpha\rangle\langle v,y^{-1}\alpha\rangle}
 {\langle\alpha,\alpha\rangle}\ \ge 0 .
\end{equation}
The total decrease on the two chains in \eqref{ord:pair} equals
\[
 \langle x(g+g^{-1})v,v\rangle
 -\langle xv,(g+g^{-1})v\rangle=0.
\]
Every step on each chain therefore has zero decrease.  Either
\(s_\alpha\in W_I\) or \(s_{y^{-1}\alpha}\in W_I\), and in the
second case \(s_\alpha y=y s_{y^{-1}\alpha}\).  It follows that
each chain stays in one \(W_I\)-double coset.  In particular there
are \(d_L,d_R\in W_I\) such that
\begin{equation}\label{ord:double}
 gx=d_L\,xg\,d_R .
\end{equation}

Let \(P\) be orthogonal projection onto \(E\), let \(g_E=g|_E\),
and set \(A=P x|_E\).  On restricting \eqref{ord:double} to \(E\)
and projecting back onto \(E\), we obtain \(g_E A=A g_E\).
For each basis vector \(e_i\in E\), \(A e_i\) is zero precisely
when \(x e_i\in I\).  Commutation with \(g_E\) propagates this
vanishing around the whole cycle of \(i\).  Consequently any
movement from \(E\) into \(I\) sends all \(b\) coordinates of a
cycle into \(I\).  This is impossible for \(b>m\).

Suppose now that \(b=m\), so \(\delta=0\) and \(k(b)\) is even.
If an outer cycle with support \(C\) goes into \(I\), its image
fills \(I\).  Let \(\sigma\) be the product of the signs of
\(x e_i\) for \(i\in C\).  On these columns the product of signs
of \(gx\) is \((-1)^{k(b)}\sigma\), since \(g|_I\) has \(k(b)\)
negative cycles.  On the right of \eqref{ord:double}, \(d_R\) fixes
each \(e_i\) in \(C\), the cycle of \(g\) on \(C\) contributes
\(-1\), and \(d_L\) has sign product \(+1\) on the whole image
\(I\).  The product is therefore \(-\sigma\), a contradiction.
The sign condition on the \emph{shorter} cycles is used precisely
here.

We have proved that \(x\) preserves \(E\) and \(I\), and that
\(x|_E=A\) commutes with \(g_E\).  Every element on either chain
preserves the two subspaces, since the initial element does and
each step multiplies on one side by a member of \(W_I\).  In
\eqref{ord:loss} orthogonality of \(\alpha\) or \(y^{-1}\alpha\)
to \(v\) now implies that \emph{both} roots are supported on \(I\).
Their signs in the restricted system are the same.  Restricting
the chains thus gives
\[
 x_I g_I\le_\delta g_I x_I,\qquad
 x_I g_I^{-1}\le_\delta g_I^{-1}x_I,\qquad
 x_I=x|_I,\quad g_I=g|_I .
\]
The remaining lengths still satisfy \eqref{ord:separation}, and
the representative on them is still \eqref{ord:choice}.  The
induction hypothesis applies with the actual sign parities of
\(x_I\) and \(g_I\), giving \(x_I g_I=g_I x_I\).  This proves the
assertion on all coordinates.
\end{proof}

\begin{corollary}\label{ord:twisted}
Under \eqref{ord:separation} there is a minimal representative \(w\)
in the given twisted class for which, for all \(x\in W\),
\[
 xw\le w\theta(x),\qquad \theta(x)w^{-1}\le w^{-1}x
 \quad\Longrightarrow\quad xw=w\theta(x).
\]
\end{corollary}

\begin{proof}
Take \(w=g t^\epsilon\) from Lemma~\ref{ord:minimum}.  Multiply the
first comparison on the right by \(t^\epsilon\) and the second on
the left by \(t^\epsilon\).  By the coset conventions these give
exactly \eqref{ord:pair}.  The resulting equality \(xg=gx\) is
equivalent to the asserted twisted equality.
\end{proof}

\section{Operators indexed by the entire centralizer}\label{gen:section}

Let \(\mathbb B\) be the Artin braid group of \(W\), and let
\(\mathbf y\) denote the positive lift of \(y\in W\). A \emph{signed
lift along a reduced expression} uses that expression and replaces
each braid generator independently by itself or its inverse.
We first construct the operators, then compute their components
in the filtration by relative position of the input and output flags.
We keep the conventions of Section~\ref{flag:section}, including
the suppression of constant Tate twists.

\subsection{Braid intertwiners on cohomology}

For \(m\in\mathbb B\) let \(M\) denote its invertible kernel,
using \(D_s\) for \(\mathbf s\) and \(E_s\) for \(\mathbf s^{-1}\).
We use the multiplication isomorphisms of
\cite[\S\S1.1--1.2]{BDR}. In particular for positive braids they
come from the canonical identifications of gallery varieties and
are compatible with concatenation by Deligne's coherence
theorem \cite[Application~2 and Th\'eor\`eme~1.5]{DeligneBraid}.
Write \(\theta M\) for the
kernel obtained by relabelling the letters. All braid multiplication
maps are \(G\)-equivariant. When comparing with Frobenius we restrict
to \(\Gamma\)-equivariance, as in \cite[\S2.3]{BDR}. We then have
\[
 (\theta M)(FB,FA)\simeq M(B,A).
\]
This identification follows for single letters by topological
invariance of the \'etale site under Frobenius. It extends to
products by proper base change and the same invariance on each
intermediate flag. For positive braids it respects the gallery
identifications.

Consider an arrow \(m:v\to w\) given by
\(m\mathbf v=\mathbf w\theta(m)\) in \(\mathbb B\). Put \(L=D_v\),
\(L'=D_w\), and choose an equivariant isomorphism
\(\alpha_m:ML\xrightarrow{\sim}L'\theta M\).
Take a unit \(\eta_M:\mathbf 1\to M^{-1}M\) and counit
\(\epsilon_M:MM^{-1}\to\mathbf 1\) satisfying the triangle
identities. These are isomorphisms since \(M\) is invertible.
Use a counit for \(\theta M\) normalized to pull back to
\(\epsilon_M\) under Frobenius. This is a separate
normalization even if \(\theta M=M\), since the action on
the trace line can contribute a field-size factor. Such a normalization
is possible since the space of maps between isomorphic invertible
kernels in degree zero is one-dimensional. In fact cancellation
reduces the endomorphisms to those of the unit, and
\[
 H^0_G(Z,K)=H^0_\Gamma(Z,K)=H^0(Z,K)=K .
\]
The restriction maps on these lines preserve the identity.
Between two isomorphic invertible kernels they likewise preserve
an isomorphism, so a transported comparison of duals on restriction
has a unique equivariant lift. Set
\[
 \phi_m=(L'\epsilon_{\theta M})\circ
           (\alpha_m\,\theta(M^{-1})).
\]
The resulting map is
\begin{equation}\label{gen:cyclic}
 \mathcal T(L)\xrightarrow{\,c_M(L)\,}
 \mathcal T(M L\,\theta(M^{-1}))
 \xrightarrow{\,\mathcal T(\phi_m)\,}\mathcal T(L').
\end{equation}
The map \(c_M(L)\) inserts \(\eta_M\) before \(L\), then rotates
the first factor \(M^{-1}\) to the end as \(\theta(M^{-1})\).
In coordinates the integral for the middle term has integrand
\begin{equation}\label{gen:integrand}
 M(B,A)\otimes L(A,FA')\otimes M^{-1}(A',B)
\end{equation}
on \(Z^3\), using \(C=FA'\) in the last step of the convolution.
Integration first in \(B\) gives \(M^{-1}M\) on \((A',A)\).
This is cyclicity in the direction inverse to the cancellation
in \cite[Proposition~2.4 and \S4.1]{BDR}. All maps on the trace
commute with \(\Gamma\).

For positive arrows choose the canonical \(\alpha_m\) from
positive multiplication. We record why the resulting operators
compose. For \(n:u\to v\) with kernel \(R\), the composite \(mn\)
has kernel \(MR\) and dual \(R^{-1}M^{-1}\). Its unit inserts
\(R^{-1}R\) and then \(M^{-1}M\) between those two factors.
Rotating the first two factors in succession gives
\[
 c_{MR}(L_0)=c_M(RL_0\theta(R^{-1}))\circ c_R(L_0)
\]
for any kernel \(L_0\). Indeed, rotating \(R^{-1}\) commutes with
the second insertion by naturality. Rotating the pair at once
makes the same substitutions on the two integration variables,
with the same symmetry of tensor factors. Likewise
\[
 \alpha_{mn}=(\alpha_m\,\theta R)\circ(M\alpha_n),
 \qquad
 \phi_{mn}=\phi_m\circ(M\phi_n\,\theta(M^{-1})).
\]
Here the counit for the product cancels the inner pair first.
The unique isomorphism between two choices of dual compatible
with the unit also identifies their counits by the triangle
identities. Its Frobenius transport identifies the normalized
counits on the relabelled duals. Thus the choice of dual leaves
\eqref{gen:cyclic} unchanged. Denoting that map for a positive
arrow by \(D(m)\), these formulas and naturality of \(c_M\) give
\(D(mn)=D(m)D(n)\).

Every arrow becomes positive after multiplication by a sufficiently
large power of the full twist \(\pi\). Indeed \(\pi\) is central,
fixed by \(\theta\), and divisible by every simple generator.
It gives an invertible operator \(D_v(\pi)\) at each object \(v\).
For \(m\pi^k\) positive put
\[
 D(m)=D(m\pi^k)D_v(\pi)^{-k}.
\]
The positive composition rule makes this independent of \(k\)
and gives the composition rule for all arrows, since
\(D_w(\pi)D(m\pi^k)=D(m\pi^k)D_v(\pi)\).
In particular the loops at \(w\) act as a group.
For a signed word any choice of equivariant intertwining isomorphism in
\eqref{gen:cyclic} gives a nonzero scalar multiple of \(D(m)\).
Indeed, composing it with the arrow \(\pi^k\) gives the formula
for \(m\pi^k\) with the composite intertwiner. After identifying
the two kernels for that positive braid, the intertwiners differ
by a scalar by the degree-zero calculation above. This freedom
does not affect independence or spanning.

For comparison with partial Frobenius on the cover see
\cite[Lemma~2.2.9 and its proof]{Eteve}. We check the direction
of pullback on ordinary flags for elementary cyclic changes. If \(v=u\theta(s)\) and \(w=su\) are reduced, put
\(M=D_s\), \(A=D_u\). Rotation of the first factor gives
\(\mathcal T(MA)\to\mathcal T(A\,\theta M)\).
Its composite with \(D(\mathbf s)\) is the identity. In fact
by naturality one may insert the unit \(M^{-1}M\) just after
the initial \(M\) before doing either rotation. Rotating the
pair \(MM^{-1}\) and then using the transported counit is the
same as using the counit before the rotations, by the product
rule above. The composite on the initial factor is therefore
\((\epsilon_M M)(M\eta_M)=1_M\). For the two positive
galleries put \(l=\ell(su)\). The map
\[
 r:X_F(su)\to X_F(u\theta(s)),\qquad
        (A_0,\ldots,A_l)\mapsto (A_1,\ldots,A_l,FA_1)
\]
is a universal homeomorphism. Indeed the omitted flag is
recovered using inverse Frobenius on the last flag.
The rotation is the inverse of \(r^*\), up to the Koszul
sign of the shifts, by the same change of variables as in
\eqref{gen:integrand}. Thus \(D(\mathbf s)=\pm r^*\).

\subsection{The leading component of a signed lift}

Suppose \(xw=w\theta(x)\) and suppose a signed lift \(m\) along
a reduced expression of \(x\) satisfies
\(m\mathbf w=\mathbf w\theta(m)\). Put
\[
 L=D_w,\qquad J=\iota^*L,\qquad d=\ell(x),\qquad t=\theta(x)^{-1}.
\]
Let \(M\) be its kernel and put \(P=\theta(M^{-1})\).
As in Lemma~\ref{flag:supp}(b), \(M\) is supported on
\(\overline O_x\) and restricts to \(K[d]\) on \(O_x\).
The same assertions hold for \(P\) with \(t\) in place of \(x\).
There are maps \(D_x\to M,\ D_t\to P\) given by extension by zero
from the two top orbits. Concretely they are the products of
identity maps and the natural maps \(D_s\to E_s\) at negative
letters, since these products give the indicated maps on the open
orbits. Use them to define
\begin{equation}\label{gen:symbol}
 \beta:D_x L D_t\longrightarrow M L P
                         \xrightarrow{\ \phi_m\ }L .
\end{equation}

\begin{lemma}\label{gen:correspondence}
The operator \eqref{gen:cyclic} has a representative in
\(H^0\mathcal E(\overline S_x)\). Its restriction to \(S_x\)
corresponds under Lemma~\ref{flag:edge} to a nonzero scalar
multiple of \(\beta_B\).
\end{lemma}

\begin{proof}
Let \(Q(A,B)\) be the proper direct image of
\eqref{gen:integrand} on forgetting \(A'\).
The unit gives \(J\to Rp_{1*}Q\), and \(\phi_m\) gives
\(Rp_{2!}Q\to J\). By adjunction their composite on cohomology
is represented in \eqref{flag:ends} by
\[
 p_1^*J\longrightarrow Q\longrightarrow p_2^!J .
\]
The factor \(M(B,A)\) puts \(Q\) on \(\overline S_x\).
We use the two closed-immersion adjunctions of
\eqref{flag:triangle} there, then restrict to its open stratum
\(S_x\). We compute the two resulting arrows separately.

\smallskip
\noindent\emph{The unit on the open stratum.}
Let \(i:Z^2\to Z^3\) be \((B,A)\mapsto(B,A,A)\) in the coordinates
\((B,A',A)\). Before integration in \(B\), the adjoint of
\(\eta_M\) for ordinary direct image is a map
\begin{equation}\label{gen:diagonal}
 i_!K\longrightarrow
 \mathcal P=M^{-1}(A',B)\otimes M(B,A).
\end{equation}
Indeed the pullback of the diagonal kernel on \((A',A)\) is
\(i_!K\). The first arrow of the correspondence is obtained by
tensoring \eqref{gen:diagonal} with \(L(A,FA')\) and integrating
in \(A'\), by the projection formula. After tensoring,
the source is supported on \(A=A'\), where the two
projections to the input flag coincide. Thus either projection
gives the same unit on cohomology.

For \eqref{gen:diagonal} use normalized duality and transposition.
For simple letters and hence for products we have
\[
 M^{-1}(A',B)=(\mathbb D_{Z^2}M)(B,A')[-2N].
\]
The duality pairings give
\[
 \begin{aligned}
 \mathbb D_{Z^3}\mathcal P
  &\simeq M(B,A')\otimes(\mathbb D_{Z^2}M)(B,A),\\
 i^!\mathcal P&\simeq R\mathcal{H}om_{Z^2}(M,M).
 \end{aligned}
\]
For the first identity, trivialize both families over a translate
of the big cell of \(B\). The pairing becomes the product duality
pairing in \(A',A\) and ordinary duality on the common base.
The second follows by \(i^!=\mathbb D i^*\mathbb D\).
Consequently \eqref{gen:diagonal} corresponds to a nonzero
endomorphism of \(M\), hence a nonzero scalar times the identity.

For precision, remove the boundary
\(\overline O_x\setminus O_x\) from each of the two pairs
\((B,A'),(B,A)\). On this open set the support of \(\mathcal P\)
is closed and is
\[
 W_x=\{(B,A',A):(B,A'),(B,A)\in O_x\}.
\]
The restricted endomorphism is still a nonzero scalar identity.
Adjunction for this closed support turns \eqref{gen:diagonal}
into a nonzero map \(i_{x!}K\to K_{W_x}[2d]\), where
\(i_x\) is the section \(A'=A\) over \(S_x\).
The projection \(W_x\to S_x\) is smooth of relative dimension
\(d\), so the Hom space of these maps in degree zero is
\(H^0(S_x,K)=K\). Its generator is the Gysin map of the section,
adjoint to the identity. With \((A,B)\in S_x\) and \(A'\)
unrestricted, the original map factors through extension by
zero from this open part of the support, since its source lies
on the section.

Now set
\[
 Y=\{(A,B,C):(A,B)\in S_x,\ (C,FB)\in O_t\}.
\]
Let \(u:Y\to S_x\) forget \(C\) and take the section
\(\sigma(A,B)=(A,B,FA)\). The map \(W_x\to Y\) over \(S_x\)
given by \(C=FA'\) is a finite universal homeomorphism. Indeed
it is the base change of Frobenius in that coordinate, up to
reduction, since \(\operatorname{pos}(FA',FB)=t\) is equivalent
to \(\operatorname{pos}(B,A')=x\). It sends \(i_x\) to \(\sigma\).
Its equivalence on \'etale sheaves identifies the two
one-dimensional spaces of section classes. In particular the
transported Gysin map is a \emph{nonzero} multiple of the Gysin
map of \(\sigma\).

By this calculation the first arrow on \(S_x\) factors, up to
that scalar, as
\begin{equation}\label{gen:sectionmap}
 J(A)\longrightarrow Ru_!\bigl(L(A,C)[2d]\bigr)
                \longrightarrow Q|_{S_x}.
\end{equation}
The first map uses \(\sigma_!K\to K_Y[2d]\) tensored with
\(L(A,C)\). The second uses the top-orbit maps in
\eqref{gen:symbol}, with the \(C\)-variable extended by zero.

\smallskip
\noindent\emph{The map to the target.}
Compose the second arrow in \eqref{gen:sectionmap} with the
supported map \(Q|_{S_x}\to p_2^!J\). Its adjoint for \(u_!\)
is
\[
 L(A,C)[2d]\longrightarrow (p_2u)^!J=J(B)[4d].
\]
This is \(\widetilde\beta[2d]\) pulled back by
\(h:Y\to V_x,\ (A,B,C)\mapsto(B,A,C,FB)\).
Indeed \(p_2u\) is the base change of \(V_x\to Z^2_{B,D}\)
by the graph \(D=FB\). Before taking the adjoint, extension by
zero on the two top orbits followed by \(\phi_m\) is exactly
\eqref{gen:symbol} in this square. For the \(A\)-variable this
uses the counit from extension by zero on \(S_x\) into the closed
support, as required by \eqref{flag:triangle}. Compact base change
and compatibility of the smooth trace with base change give the
asserted adjoint.

Finally for a map \(a:H\to u^*H'\), applying \(Ru_!\) to
\(a[2d]\) between insertion of the section class and the trace
\(Ru_!u^!H'\to H'\) gives \(\sigma^*a\).
This follows by the projection formula and the composition of
counits for \(u\sigma=\mathrm{id}\).
Apply this with \(H=L(A,C)\), \(H'=p_2^!J\) and
\(a=h^*\widetilde\beta\).
Thus the component on \(S_x\) is a nonzero scalar times the pullback
along \(h\sigma\), which is \eqref{flag:graph}.
Lemmas~\ref{flag:supp}(c) and~\ref{flag:edge} identify this class
with the same multiple of \(\beta_B\).
\end{proof}

\begin{proposition}\label{gen:edge}
Let \(m\mathbf w=\mathbf w\theta(m)\), with \(m\) a signed
lift along a reduced expression of \(x\). Then \(D(m)\) has a
representative supported on \(\operatorname{pos}(B,A)\le x\)
with nonzero component in \(H^0\mathcal E(S_x)\).
\end{proposition}

\begin{proof}
By Lemma~\ref{gen:correspondence} it remains to prove that the
ordinary map \(\beta_B\) in \eqref{gen:symbol} is nonzero.
We prove this by a finite form of torus localization. We give
the argument because nonvanishing is needed after forgetting
equivariance.

Choose a maximal torus \(T\simeq\mathbb G_m^r\) of \(G_B\).
For each \(a\ge 1\) use the product of the standard torus torsors
\[
 P_a=(\mathbb A^{a+1}\setminus\{0\})^r
 \longrightarrow Q_a=(\mathbb P^a)^r .
\]
The hyperplane classes \(h_i\) give
\[
 H^\bullet(Q_a,K)=K[h_1,\ldots,h_r]/(h_1^{a+1},\ldots,h_r^{a+1}).
\]
For a \(T\)-space \(X\) write \(X_a=P_a\times^T X\).
Equivariant complexes and maps give complexes and maps on \(X_a\)
by descent. Over a trivialization these are products with the
original complexes and maps. In particular the construction
commutes with the relative convolutions used below by base change.

If \(\beta_B=0\) then its descended map on \(Z_a\) vanishes for
every \(a\). In fact the ordinary Hom complex on a fibre is
\[
 R\operatorname{Hom}_Z(D_{B,x}L D_t,L_B)=\mathcal V_x\simeq K[0].
\]
By local triviality the direct image of the internal Hom on
\(Z_a\) to \(Q_a\) is a local system in degree zero. The map is
therefore a section determined by its values on fibres, proving
the assertion.

We test the descended map at the unique \(T\)-fixed endpoint
\(D\) in \(C_w(B)\). This means restriction
along the corresponding section of \(Z_a\). The target there is
\(K_{Q_a}[\ell(w)]\). We claim that the cohomology of the cone of
this restricted map is annihilated by a single nonzero polynomial
in the \(h_i\), independent of \(a\). Here nonzero refers to the
polynomial ring before quotienting. For a nonzero character
\(\chi\) of \(T\), the associated line bundle has first Chern
class a nonzero linear form \(\lambda_\chi\) in the \(h_i\),
up to the sign convention for associated bundles. On a stratum
with a nowhere vanishing coordinate of weight \(\chi\), the
pullback of that line bundle has a nowhere vanishing section.
Thus \(\lambda_\chi\) kills compactly supported cohomology of the
associated stratum with any coefficients.

To prove the claim, omit the isomorphism \(\phi_m\) in
\eqref{gen:symbol}. Expand both outer factors on the two sides
into their \(d\) simple steps, retaining \(L\) as one factor.
By proper base change the cone is obtained by integration over
the \(2d\) intermediate flags of the cone of the tensor product
map. Use product Schubert cells for these flags relative to \(B,T\).
In root coordinates \(T\) acts diagonally with nonzero weights.
Within each product cell stratify by the first nonzero coordinate,
leaving the origin as a fixed tuple. The strata with a nonzero
coordinate are covered by the preceding observation.

At a fixed tuple every outer step is a pair of \(T\)-fixed flags.
A step outside its panel gives zero on both sides. At distinct
flags in the same panel the simple maps are isomorphisms.
A stationary positive step gives zero on both sides. Thus the
only possible contribution is from a stationary negative step,
where the source vanishes and the target includes \(E_s(R,R)\)
for a fixed flag \(R\).

We check that this last factor, even when tensored with any
complex on \(Q_a\), gives cohomology killed by a nonzero linear
form independent of \(a\). Let \(R'\) be the other fixed flag in
the \(s\)-panel through \(R\). Integrate
\(D_s(R',H)\otimes E_s(H,R)\) over the intermediate flag \(H\)
in the associated family over \(Q_a\). The result is zero since
\(D_s E_s=\mathbf 1\) and \(R'\ne R\). This remains true after
tensoring with the given complex from the base.
The first factor restricts \(H\) to the panel minus \(R'\).
At \(H=R\) the integrand gives \(E_s(R,R)[1]\) tensored with the
given complex. On the complement of both fixed flags a root
coordinate of the panel is nowhere zero. Localization at \(R\)
therefore identifies the cohomology in question, up to shift,
with compactly supported cohomology killed by the linear form of
that root.

These strata give a finite filtration by localization triangles,
first by product cells and then by the indicated coordinate
conditions. In an exact sequence, annihilators for the two outer
terms multiply to an annihilator for the middle term.
The product of the finitely many linear forms above, or \(1\)
if none is required, proves the claim. All integrations used here
are over proper flag products or by extension by zero from
the indicated strata, and \(Q_a\) is proper.

Take \(a\) larger than the polynomial degree of this product.
Its image in \(H^\bullet(Q_a,K)\) is nonzero. If the restricted
map were zero, the cohomology of its target
\(K_{Q_a}[\ell(w)]\) would inject into that of the cone, which
is impossible by applying the product to the shifted unit.
Hence \(\beta_B\ne0\), as required.
\end{proof}

\subsection{Reduced paths of minimal chambers}

For paths along one rotation space compare
\cite[Lemma~32.4 and the proof of Proposition~31.9]{BZhang}.
Here we need a path of minimum gallery length with several
rotation angles.

Use the signed coordinates of Section~\ref{ord:section}, and
let \(\mathcal C\) be the fundamental chamber. Write \(d(A,A')\)
for the number of reflecting hyperplanes separating two chambers,
equivalently their gallery distance. For \(g=w t^\epsilon\) we have
\[
 d(y\mathcal C,g y\mathcal C)=\ell(y^{-1}w\theta(y))
 \qquad(y\in W),
\]
since \(t^\epsilon\) preserves \(\mathcal C\).
The surjectivity of the path map to the centralizer for elliptic
classes is known \cite[Corollary~4.4]{HN}. Here we need paths
whose length is the Coxeter length of their image.

\begin{lemma}\label{gen:paths}
For the representative \(g\) of \eqref{ord:choice} and every
\(x\in C_W(g)\) there is a gallery from \(\mathcal C\) to
\(x\mathcal C\) of length \(\ell(x)\) all of whose chambers \(A\)
minimize \(d(A,gA)\).
\end{lemma}
\begin{proof}
Compare the wall-crossing argument of
\cite[Proposition~2.3]{HN}. Here the gallery must also
have the prescribed length \(\ell(x)\).
For each occurring length \(b\) take the real subspace \(K_b\)
of its coordinate block defined by
\((g+g^{-1})v=2\cos(\pi/b)v\).
It contains the vector of \eqref{ord:sines} by \eqref{ord:rotate}.
For \(b>1\) the polynomial
\(X^2-2\cos(\pi/b)X+1\) annihilates \(g|_{K_b}\) and has no real
root. For \(b=1\) the entire block is \(K_1\), with \(g=-1\).
Commutation implies that \(x\) preserves each block, since the
orbit of a signed basis vector on a negative \(b\)-cycle has
size \(2b\). It then preserves \(K_b\).

Assign each reflecting hyperplane to the largest block length
among the coordinates of its equation. This assignment is
preserved by \(g\) and \(x\). The equation restricts to a nonzero
linear form on the assigned \(K_b\) by \eqref{ord:sines}.
For a vector in each \(K_b\) avoiding the assigned hyperplanes,
read the sign of each root from its assigned vector. These signs
define an actual chamber. Indeed add the vectors in increasing
order of \(b\), scaling each sufficiently high that its nonzero
evaluations dominate all contributions from smaller blocks.
The vectors of \eqref{ord:sines} give \(\mathcal C\), and their
\(x\)-translates give \(x\mathcal C\).

Change the vectors one block at a time. In each \(K_b\) choose
a segment with generic endpoints in the prescribed initial and
final regions. It crosses exactly the separating hyperplanes of
the restricted arrangement, one at a time, with proportional
equations counted together. At one such crossing let \(v\) be
the point on the segment and let \(\mathcal L\) be the set of
original hyperplanes whose signs change there.

Suppose first that \(b>1\). For \(H=\ker\alpha\) in \(\mathcal L\)
neither \(gH\) nor \(g^{-1}H\) belongs to \(\mathcal L\).
Otherwise proportionality of the restricted equations would
give an invariant real line in \(K_b^*\). Therefore
\(\langle\alpha,gv\rangle\) and \(\langle\alpha,g^{-1}v\rangle\)
are nonzero, and they are opposite since their sum is
\(2\cos(\pi/b)\langle\alpha,v\rangle=0\).
Realize the signs just before and after the crossing by chambers
and join them by a shortest gallery. It crosses exactly the
members of \(\mathcal L\), each once. At a step across \(H\)
the only terms in \(d(A,gA)\) which can change are those for
\(H\) and \(gH\). They compare the sign at \(H\) in \(A\)
with its signs in \(gA\) and \(g^{-1}A\), respectively.
These latter signs stay fixed and opposite throughout the
short gallery, because the equations for \(g^{-1}H,gH\) keep
their signs. Thus the two terms always sum to one.
For \(b=1\) every assigned normal is reversed by \(g\), so its
hyperplane always contributes one. The same constancy follows.

The starting distance is minimal by Lemma~\ref{ord:minimum}.
The concatenated gallery preserves it, and each separating
hyperplane is used exactly once. This proves both assertions.
\end{proof}

\begin{lemma}\label{gen:lift}
Let \(s\) be a simple reflection, let \(v\theta\) be elliptic
and put \(v'=s v\theta(s)\). If \(\ell(v')=\ell(v)\),
there exists a sign \(\varepsilon\in\{1,-1\}\) such that
\[
 \mathbf s^\varepsilon\mathbf v'
         =\mathbf v\theta(\mathbf s^\varepsilon).
\]
Consequently every \(x\) of Lemma~\ref{gen:paths} admits a signed
lift along a reduced expression centralizing \(\mathbf w\theta\).
\end{lemma}
\begin{proof}
At least one of \(s\) on the left of \(v\) and \(\theta(s)\)
on its right is a descent. Otherwise \(v\alpha_{\theta(s)}\)
is positive and \(sv\alpha_{\theta(s)}\) negative by the length
assumption. Thus \(v\alpha_{\theta(s)}=\alpha_s\), giving a
nonzero fixed vector of \(v\theta\).
If \(v=su\) is reduced, then \(v'=u\theta(s)\) is reduced
and we can take \(\varepsilon=1\). If \(v=u\theta(s)\) is
reduced, then \(v'=su\) is reduced and we can take
\(\varepsilon=-1\).

Write the successive chambers of Lemma~\ref{gen:paths} as
\(y_i\mathcal C\), where \(y_0=1\), \(y_i=y_{i-1}s_i\),
\(y_r=x\). Then \(v_i=y_i^{-1}w\theta(y_i)\) has constant
length, \(v_i=s_i v_{i-1}\theta(s_i)\), and \(v_0=v_r=w\).
Applying the first assertion at each step gives
\(m\mathbf w=\mathbf w\theta(m)\) for
\(m=\mathbf s_1^{\varepsilon_1}\cdots\mathbf s_r^{\varepsilon_r}\).
The underlying expression for \(x\) is reduced by the lemma.
\end{proof}

For good roots in split type compare
\cite[Theorem~1.0.8]{Eteve}. For periodic data,
\cite[Theorem~85.1(ii) and Proposition~88.9]{BZhang}
discusses surjectivity and a basis after an extension of the
field and iteration of the braid. In the basis statement
there the extension degree is a sufficiently large prime in
a specified congruence class. Here we work at the original
field size and choose lifts by their support on pairs of flags.
The signed list need not have a common cycle length.

\begin{theorem}[Centralizer spanning]\label{gen:span}
Let \(w\) be a minimum in an elliptic twisted class of the types
of Section~\ref{ord:section} satisfying \eqref{ord:separation}.
Then the action induces a surjection
\[
 K[C_{\mathbb B}(\mathbf w\theta)]
 \longrightarrow
 \operatorname{End}_\Gamma\!\left(\bigoplus_i H_c^i(X(w),K)\right).
\]
For the representative of \eqref{ord:choice} a basis is given by
the operators of one centralizing signed lift along a reduced
expression for each \(x\in C_W(g)\).
\end{theorem}
\begin{proof}
First take \(w=g t^\epsilon\) from \eqref{ord:choice}.
By Corollary~\ref{ord:twisted}, \eqref{flag:graded} applies.
Choose a linear extension \(x_1,\ldots,x_{|W|}\) of Bruhat order,
and let \(Y_j=\bigcup_{i\le j}S_{x_i}\), with \(Y_0=\varnothing\).
These unions are closed. From \eqref{flag:triangle} we have
\[
 0\longrightarrow H^0\mathcal E(Y_{j-1})\longrightarrow
 H^0\mathcal E(Y_j)\longrightarrow H^0\mathcal E(S_{x_j}).
\]
The injection holds since \(H^{-1}\mathcal E(S_{x_j})=0\).
The last space has dimension one for \(x_j\in C_W(g)\) and
vanishes otherwise. In the former case Lemma~\ref{gen:lift} and
Proposition~\ref{gen:edge} give an operator supported on
\(\overline S_{x_j}\subseteq Y_j\) with nonzero image in that
space. Thus each such operator adds exactly one basis vector,
and induction gives a basis of \(H^0\mathcal E(Z^2)\).
By \eqref{flag:ends} and semisimplicity this is the algebra of
degree-preserving endomorphisms. Theorem~\ref{flag:two} makes
every \(\Gamma\)-endomorphism of the direct sum degree-preserving.

Now let \(v\) be any other minimum in the same twisted class.
By \cite[Corollary~4.3]{HN} the minima in an elliptic class
are joined by successive conjugations by simple reflections
of unchanged length. The first assertion of Lemma~\ref{gen:lift}
along such a path supplies \(b:v\to w\), so
\(b\mathbf v=\mathbf w\theta(b)\).
Conjugation \(m\mapsto b m b^{-1}\) identifies
\(C_{\mathbb B}(\mathbf v\theta)\) with
\(C_{\mathbb B}(\mathbf w\theta)\).
The composition law for arrows gives
\[
 D(b m b^{-1})=D(b)D(m)D(b)^{-1}.
\]
Since the shifts of the two traces agree, \(D(b)\) identifies
the cohomology degree by degree. It therefore transports the
spanning assertion to \(v\). Explicitly, let \(\bar b\)
be the image of \(b\) in \(W\) and write \(m_y\) for the
chosen lift at \(w\) of \(y\in C_W(w\theta)\).
The transported basis at \(v\) is
\[
      D\!\left(b^{-1} m_{\bar b x\bar b^{-1}} b\right),
                      \qquad x\in C_W(v\theta).
\]
Its indexing uses conjugation of Weyl group centralizers.
There is no requirement that these transported lifts follow
reduced expressions of \(x\).

Each step of Lemma~\ref{gen:lift} is an elementary cyclic change
or its inverse. Thus, up to nonzero scalars, the basis operators
just obtained are composites of pullbacks by the cyclic maps
of \cite[\S5.2.1]{DMR} and their inverses. This description
only uses those arrows. The action for roots constructed in
\cite[Proposition~5.2.5(ii)]{DMR} uses the embedding into the
variety of the full twist.
\end{proof}

\begin{example}
In split type \(B_2\) use \(s\) for the interchange and \(t\)
for the first sign change. The negative two-cycle \(w=ts\)
satisfies \eqref{ord:separation}. Its centralizer is cyclic
of order four, since \(w\) is a quarter turn. With
\(\mathbf c=\mathbf t\mathbf s\), take the four lifts
\[
               1,\quad\mathbf c,\quad\mathbf c^2,\quad
               \mathbf c^{-1}.
\]
Their supports have top indices of lengths \(0,2,4,2\),
respectively. The third word is the longest lift, and
the fourth is a signed lift along \(st\). Each centralizes
\(\mathbf c\), so the four operators form a basis by the proof
above. Only the indexing group has been taken to have order
four in this argument.
\end{example}

\begin{example}[Why the basis is transported]\label{gen:badlift}
In split \(B_3\) record the signed images of the ordered
basis vectors by their indices, using a minus sign for a
negated vector. Put \(g=(3,-2,-1)\). Its negative cycles
have lengths \(2,1\), it is separated, and its length
\(3+2=5\) is minimal by Lemma~\ref{ord:minimum}.
The element \(x=g^2=(-1,2,-3)\) centralizes \(g\).
Yet no signed lift along a reduced expression of \(x\)
centralizes \(\mathbf g\).

To see this, index a free abelian group by the reflecting
hyperplanes. Let \(\bar a\) denote the projection of a
braid \(a\) to \(W\) and use the cocycle
of \cite[Proposition~2.1]{DigneCocycle},
\[
 N(\mathbf s)=[H_s],\qquad N(ab)=N(a)+\bar a N(b).
\]
Here \([H_s]\) is the basis vector of the reflecting wall
of \(s\), and \(W\) permutes the basis. Put \(I(y)\) equal
to the hyperplanes whose positive roots are negated in
sign by \(y^{-1}\). A reduced gallery crosses precisely
these walls once, so \(N(\mathbf y)=\mathbf1_{I(y)}\).
For a signed lift \(a\) along a reduced expression for \(x\),
the vector \(v=N(a)\) is supported on \(I(x)\), since replacing
a letter by its inverse changes only the sign of its contribution.
If \(a\) centralized \(\mathbf g\), we would have
\[
 v_H-v_{g^{-1}H}=
  \mathbf1_{I(g)}(H)-\mathbf1_{I(g)}(x^{-1}H).
\]
Take the walls \(A,B,C,D\) of \(e_2-e_1,e_3-e_2,e_2+e_1,
e_2+e_3\), respectively. Then \(g^{-1}A=B,\ g^{-1}B=C\)
and \(x^{-1}A=C,\ x^{-1}B=D\). Only \(C,D\) of these
four walls are in \(I(g)\). Thus \(v_A-v_B=v_B-v_C=-1\).
But \(A,C\notin I(x)\), so \(v_A=v_C=0\), a contradiction.
\end{example}

\section{The converse and the endomorphism algebra}\label{p3:section}
Here \(\delta\) again distinguishes the root systems, as in
Section~\ref{ord:section}. The power of Frobenius used to define
weights is \(F^f\) as in Section~\ref{prelim}. We take \(B_n,C_n\) with \(n\ge1\)
and \(D_n\) with \(n\ge4\), including the standard graph involution
in the latter case. For \(D_4\) this means an involution fixing the
third end node, up to renumbering. The proof is unchanged for
any central isogeny. Indeed it takes place on the same flag variety
and uses the unipotent trace formula for the given connected group.
We do not change the group of rational points by a surjectivity
assumption on a central isogeny.

\begin{theorem}\label{p3:main}
Let \(w\) have minimum length in an elliptic \(\theta\)-class of one of
the indicated types. For every ordinary defining field and every
characteristic-zero field of coefficients \(K=\overline{\mathbb Q}_\ell\)
as above, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The separation condition \eqref{ord:separation} holds.
\item Different cohomological degrees of \(X(w)\) are disjoint.
\item Even and odd cohomology of \(X(w)\) are disjoint.
\item Even cohomology of \(X(w)\) is disjoint from the ordinary
representation dual of odd cohomology.
\end{enumerate}
If they hold, write \(R_w=\sum_i(-1)^i[H_c^i(X(w),K)]\) and
\(m_\rho=|\langle R_w,\rho\rangle_\Gamma|\) for each irreducible \(\rho\).
Then
\begin{align}
 \operatorname{End}_\Gamma(H_c^\bullet(X(w)))
 &\simeq\prod_{m_\rho>0}\operatorname{Mat}_{m_\rho}(K),\label{p3:end}\\
 \dim\operatorname{End}_\Gamma(H_c^\bullet(X(w)))
 &= |C_W(w\theta)|=2^{\delta-1}\prod_b(2b)^{u_b}u_b!.\label{p3:size}
\end{align}
The matrix decomposition is noncanonical.
\end{theorem}

\subsection{What minimum length and the trace formula give}
By the finite Coxeter strong conjugacy theorem
\cite[Theorems 3.1 and 3.2]{HN}, any two minima are related by
a chain of twisted conjugations \(y=a x\theta(a)^{-1}\) with
\(\ell(y)=\ell(x)\) and one of \(ax,x\theta(a)^{-1}\)
length additive. In the first case
\(\mathbf a\mathbf x=\mathbf y\theta(\mathbf a)\).
In the second use
\(\mathbf x\,\theta(\mathbf{a^{-1}})=\mathbf{a^{-1}}\mathbf y\).
Thus the two lifts are conjugate in the braid coset. Cyclic
cancellation as in \eqref{gen:cyclic}, or \cite[Theorem 4.1]{BDR},
identifies actual cohomology in each degree. This allows different
choices of minimum for the two implications.

Use the virtual characters \(U_j\) of \eqref{p3:dmr} for this
minimum. The following duality observation permits the same
argument to handle the two parity tests.

Each \(R_z\) is self-dual as a virtual character. One can see this
directly by inclusion-exclusion on a reduced gallery. The character
of each degree in any fully closed subgallery is rational
\cite[Proposition 3.3.10(ii)]{DMR}. 

Consequently every \(U_j\) in \eqref{p3:dmr} is
self-dual. No self-duality assertion about the individual constituents
is necessary here.

If either (iii) or (iv) holds, the numbers
\(\langle U_i,U_j\rangle_\Gamma\) are all nonnegative. For (iii)
each label has one parity and thus one sign in all the alternating
sums in which it occurs. For (iv), pair the second alternating
sum after dualizing it. All terms of opposite parity vanish, and
the virtual character being paired is unchanged.
Conversely, under (i), Corollary~\ref{ord:twisted} and
Theorem~\ref{flag:two} imply (ii), hence (iii).
Since \(R_w\) is self-dual, (ii) forces the signs of dual labels
to agree whenever they occur, giving (iv) as well. It remains to
deduce separation from nonnegative pairings.

\subsection{The signed character calculation}
Here we give the calculation also for the odd sign coset in type \(D\).
It uses the two-diagram character rule of Halverson and Ram
\cite{HRclassical,HR}. We supply details to specify the normalization
and the treatment of the split diagrams. Put
\(\kappa_\delta=2^{1-\delta}\).
Write \(s_i\) for the adjacent interchange of coordinates \(i,i+1\).
In order of increasing lengths \(d\), after \(m\) coordinates have been
used, take the block of \cite[\S\S2.2--2.3]{LusUnip}
in the split convention, also using its signed expression
in the odd coset,
\[
 s_m\cdots s_1\,t\,s_1\cdots s_{m+d-1}
\]
with empty strings omitted. It is a sign change at \(m+1\) times the
ordinary cycle on the new support. Its length as written is \(2m+d\).
The whole expression realizes the lower bound of
Lemma~\ref{ord:minimum}. For \(D\) push every \(t\) through the ordinary
letters to the right by diagram conjugation. This removes exactly
one letter per cycle from the length count, leaving \(t^\epsilon\)
on the right. The remaining word is therefore a reduced word for \(w\).

We use the signed Hecke modules and the diagonal elements
\(L_i\) of Section~\ref{preI:signed}. For \(\delta=0\)
the lift of the sorted word acts by \(T_wT_0^\epsilon\)
on the auxiliary signed module.

\subsection{Ribbons and a Gram matrix}

The negative block displayed above acts by
\[
 B_{m,d}=u^m L_{m+1}T_{m+1}\cdots T_{m+d-1}.
\]
The following rule for its contribution fixes all signs and shifts. It is the
single-ribbon case of the character formulas in \cite[Theorems 2.15 and
2.17]{HR}. A ribbon is an edge-connected skew diagram
containing no square of four boxes. Its height is its number of
rows minus one.

\begin{lemma}\label{p3:ribbon}
In computing the trace of a product of successive negative blocks, fix the
bitableau shapes at the start and end of each block. The contributions
multiply. The block \(B_{m,d}\) contributes zero unless its \(d\) new boxes
form a single ribbon in one diagram. A ribbon of height \(h\) contributes
\(u^m(-1)^h\) times the residue of its northeast box.
\end{lemma}
\begin{proof}
Write \(v=\sqrt u\). In the notation of \cite[(2.9)]{HR}
one has \(B_{m,d}=v^{2m+d-1}R^{(1)}_{m+1,m+d}\).
The factorization by intermediate shapes is
\cite[Proposition~2.12 and Theorem~2.15]{HR}. By
\cite[Theorem~2.17]{HR}, for superscript one only a
single connected ribbon survives. Indeed for more than one
component all the complete symmetric functions there have
negative subscript. If the ribbon has \(l\) horizontal and
\(h\) vertical steps, the factor for \(R^{(1)}\) is
\(v^l(-v^{-1})^h\) times the product of the sharp-corner
residues divided by the product of the dull-corner residues.
A sharp corner has neither an upper nor a left neighbour
in the ribbon, and a dull corner has both.

The quotient is the product of the leftmost residues in
all rows divided by the product of the rightmost residues
in all rows except the top. Indeed consecutive rows meet
in one column. A leftmost box with an upper neighbour is
also the rightmost box of its row and cancels. All other
uncancelled factors give exactly the indicated corners.
Thus the quotient is \(u^{-l}\) times the northeast
residue. Since \(l+h=d-1\), multiplication by
\(v^{2m+d-1}\) proves the assertion, including \(d=1\).
This agrees with the normalization in \cite[(2.4)]{ZPart}.

\end{proof}

For the cycle partition \(\lambda\), write \(F_\lambda(C;u)\)
as in Section~\ref{preI:sites}. By Lemma~\ref{p3:ribbon},
\eqref{p3:up} gives the traces in the signed algebra.
In \(P(u,v)\) the two arguments are independent variables.

\begin{proposition}\label{p3:normalization}
The \(U_j\) for odd \(j\) vanish as virtual characters. For the
matrix \(G_{ab}=\langle U_{2a},U_{2b}\rangle_\Gamma\), put
\(P(u,v)=\sum_{a,b}G_{ab}u^av^b\). Then
\[
 P(u,v)=\kappa_\delta^{-1}\sum_C F_\lambda(C;u)F_\lambda(C;v).
\]
\end{proposition}
\begin{proof}
The assertions follow from \eqref{p3:dmr}, the orthonormality
there and the integral exponents in \eqref{p3:up}, once we have
verified the multiplicities in type \(D\). For the split
case compare \cite[proof of Theorem~3.3]{ZClass}. The signed word acts
by \(T_wT_0^\epsilon\), by moving each \(T_0\) to the right.
For unequal diagrams interchanging the diagrams multiplies
the trace by \((-1)^\epsilon\). Thus their two products give
twice the product for one choice of extension. For equal diagrams
and \(\epsilon=1\) the trace vanishes by anticommutation with
\(\Omega\), and neither of the split labels is stable.

For equal diagrams and \(\epsilon=0\) we have
\(\operatorname{Tr}(\Omega T_w)=0\). Indeed the first block
\(B_{0,d}\) is invertible and anticommutes with \(\Omega\).
It commutes with each later block, because the later ordinary
generators have indices at least \(d+1\), and the later diagonal
\(L_j\), \(j>d\), record boxes unaffected by the first block.
Conjugating \(\Omega T_w\) by that block negates it. Thus each
split trace is half the unsplit trace. Their two products at
\(u,v\) contribute half the unsplit product, as required.
\end{proof}

\subsection{An inequality on the unit circle}
Write the distinct parts increasingly as \(b_1<\cdots<b_s\), with multiplicities \(u_i:=u_{b_i}\), using the subscript \(i\) locally. Put
\[
      M_i=\sum_{l<i}u_l b_l,\qquad h_i=\sum_{l<i}u_l .
\]
For the rest of the proof take \(u=v^2\), with the
operators \(A_k(l),X_d,Y_d\) and the normal-ordering
identity \eqref{p3:normformula} of Section~\ref{preI:sites}.

\subsection{The first nonzero even moment}\label{moment:section}

The off-diagonal entries of \(G\) can have both signs. The following
statistic detects the first order at which the weighted character
distinguishes a failure of \eqref{ord:separation}. For each occurring
\(d\), let \(\mathcal L_d\) be the multiset of all parts strictly
smaller than \(d\). For a submultiset \(J\) write \(|J|\) for
its cardinality and \(s(J)\) for its sum. Define
\begin{equation}\label{moment:index}
 \begin{split}
 \alpha_d=\min\big(&\{\,|J|:s(J)>d\,\}\\
              &{}\cup\{\,|J|:s(J)=d,\ \delta=1\,\}\\
              &{}\cup\{\,|J|-1:s(J)=d,\ |J|\text{ odd}\,\}\big),
              \qquad J\subseteq\mathcal L_d ,
 \end{split}
\end{equation}
where the minimum of the empty set is \(\infty\). Put
\(\alpha=\min_d\alpha_d\). A finite value is at least two.
In particular \(\alpha=\infty\) is exactly \eqref{ord:separation}.
Indeed if the sum of all shorter parts equals \(d\), equality
requires the whole multiset. If the sum is larger, the first
set in \eqref{moment:index} is nonempty.

\begin{theorem}\label{p3:necessary}
For \(r\ge1\) put
\[
                  D_r=\sum_{a,b}(a-b)^{2r}G_{ab}.
\]
Then \(D_r=0\) for \(1\le r<\alpha\). If \(\alpha<\infty\), then
\((-1)^\alpha D_\alpha>0\). In particular entrywise nonnegativity
of \(G\) implies \eqref{ord:separation}.
\end{theorem}

\begin{proof}

Write \(f_1=\vac\), \(f_{i+1}=X_{b_i}^{u_i}f_i\) and
\(p_i=(2b_i)^{u_i}u_i!\). 

At \(v=1\) one has \(Y_{b_i}f_i=0\) because
\(Y_{b_i}\) commutes with \(X_c\) for \(c<b_i\) by
\eqref{p3:torus} and kills \(\vac\). The scalar factors relating
the \(X_d\) to \eqref{p3:up} have modulus one. Iterating
\eqref{p3:normformula} and using Proposition~\ref{p3:normalization}
gives, for \(|v|=1\) and \(u=v^2\),
\begin{equation}\label{p3:normineq}
 \begin{split}
 \kappa_\delta\big(P(u,u^{-1})-P(1,1)\big)
   &=\sum_i\left(\prod_{l>i}p_l\right)
       \sum_{j=1}^{u_i}\binom{u_i}j^2(u_i-j)!(2b_i)^{u_i-j}
                          \|Y_{b_i}^j f_i\|^2 .
 \end{split}
\end{equation}
In particular \(\kappa_\delta P(1,1)=\prod_i p_i\).

We claim that the order of \(Y_df_i\) at \(v=1\) for \(d=b_i\)
is precisely \(\alpha_d\). Here the order of a vector is the
minimum of its coordinate orders, with order \(\infty\) for zero.
Write \(v=\exp(t)\) for real \(t>0\) and
\(f_i=X_{c_1}\cdots X_{c_h}\vac\), where the \(c_j\) list
\(\mathcal L_d\) in decreasing order. Pass \(Y_d\) to the right,
using at each letter the sum of the commuting term and the
commutator term. Stop each branch as soon as its moving shift
becomes nonnegative. A branch with negative shift reaching the
vacuum vanishes. The others are indexed by the nonempty sets
\(J\) of selected commutator positions, with
\[
          s(J)-c_{\max J}<d\le s(J).
\]
In this formula \(s(J)\) counts the parts at the selected positions.
At a selected position with part \(c\), if the moving letter is
\(A_{-a}(l)\), its replacement is
\[
                [a+lc]_v A_{c-a}(l+1).
\]
The first bracket has \(a=d,\ l=-1,\ d>c\). At every subsequent
selection \(a>0,\ l\ge0\), so each bracket has order one with
positive leading coefficient. If \(r=|J|\), their product has
order \(r\). All uses of \eqref{p3:torus} are allowed, since a
zero shift requires at least two selections.

For \(s(J)>d\) all remaining moves have positive shifts, so the
resulting order is at least \(r\). For \(s(J)=d\) the moving
letter is \(A_0(r-1)\). Its diagonal entry on any configuration
equals \(H_{r-1}^\delta\) plus a function vanishing at \(t=0\).
Indeed on each board the same finite number of occupied sites has
been removed and inserted. By \eqref{p3:vacrules}, for odd \(r\)
the first term has a simple pole with positive leading coefficient.
For even \(r\) it is one if \(\delta=1\) and zero if \(\delta=0\).
Hence the respective lower bounds on the order, including the
brackets, are \(r-1,r,r+1\). In the last case the branch vanishes
if \(\max J=h\), since the zero shift acts on the vacuum. Otherwise
adding one unused position gives a strict excess of cardinality
\(r+1\). Thus every nonvanishing branch has order at least
\(\alpha_d\).

To prove sharpness, suppose \(\alpha_d\) is finite. Examine the
coefficient of the configuration with just one row of length
\(M_i-d\) in \(X\), with the vacuum understood at length zero.
All positive moves in a contributing path must extend that same
row, because adding a ribbon only enlarges a diagram. There is
exactly one such choice for every positive shift and it has a
positive coefficient with nonzero limit. On a row of length \(a\)
the extra term in the diagonal entry of \(A_0(l)\), \(l>0\), is
\[
 v^{\delta l}\big(v^{l(2a-1)}-v^{-l}\big).
\]
It is zero for \(a=0\) and has order one with positive leading
coefficient for \(a>0\). All the lower bounds just obtained are
therefore attained on this coordinate for each surviving branch,
without cancellation.

It remains to check that the minimum in \eqref{moment:index}
is attained by such a branch. An exact sum listed there stops at
its last selection and gives the specified order, using the
smaller cost if both equality rules apply. For a strict excess,
take the selected positions up to the first time their sum reaches
or exceeds \(d\). A strict crossing costs at most the cardinality
of the initial selection. At an exact crossing there is at least
one further selected position, now in the unused suffix. Hence
even the cost \(r+1\) in type \(D\) is attained and does not
exceed the original cardinality. This proves the claim, including
the case of infinite order by the lower bound.

Substitute \(v=\exp(\mathrm i t)\), where \(\mathrm i^2=-1\).
This change preserves the order at \(1\) of every Laurent
polynomial. Since the matrices \(Y_d\) are regular there,
the \(j\)-th power applied to \(f_i\) has order at least that
of \(Y_df_i\) for \(j\ge1\). The sum of squares
\eqref{p3:normineq} thus vanishes identically if \(\alpha=\infty\)
and otherwise has order \(2\alpha\) with positive leading
coefficient, by its \(j=1\) terms. On the left the coefficient
at \(t^{2r}\), \(r\ge1\), equals
\(\kappa_\delta(-1)^r2^{2r}D_r/(2r)!\). This proves the moment
assertions. Finally \(D_1=0\) in every case. If \(G\) is
entrywise nonnegative, every off-diagonal entry is then zero,
forcing \(\alpha=\infty\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{p3:main}]
Theorem~\ref{p3:necessary} completes the implications. Under (ii) the
absolute Euler multiplicity is the actual multiplicity, so
Schur's lemma gives \eqref{p3:end}. Taking dimensions and using
Deligne--Lusztig orthogonality gives the centralizer order.
On the \(u_b\) signed cycles the centralizer may permute the
cycles and rotate each signed orbit of size \(2b\) independently.
For \(\delta=0\) its sign character is onto by a single rotation.
This proves \eqref{p3:size}. Theorem~\ref{gen:span} supplies the
operators in this algebra. Together with
Theorem~\ref{p3:necessary} this proves the equivalences,
the centralizer statement and the moment criterion in
Theorem~\ref{mainI}. The assertions on positive classes
follow in Example~\ref{ex:positive} and
Theorem~\ref{prim:main}.
\end{proof}

\begin{corollary}\label{p3:exist}
An elliptic twisted class of the types considered here has
a minimum satisfying \eqref{flag:order} if and only if its
cycle lengths satisfy \eqref{ord:separation}. When separation
fails, for every minimum there is an \(x\) satisfying both
inequalities with \(xw\ne w\theta(x)\).
\end{corollary}
\begin{proof}
Corollary~\ref{ord:twisted} proves existence in the separated
case. Conversely, existence gives disjointness by
Theorem~\ref{flag:two} and hence separation by
Theorem~\ref{p3:main}. Negating \eqref{flag:order} gives
the final assertion.
\end{proof}

\begin{example}
In \(B_4\) write a signed permutation as the list of signed
indices of the images of \(e_1,\ldots,e_4\). Take
\(w=(-1,-2,4,-3)\) and \(x=(-3,-4,1,2)\).
The cycle lengths of \(w\) are \(2,1,1\), and
\(\ell(w)=10\) is minimal. Denote the first sign change by
\(0\) and \(s_i\) by its index in words. Here are reduced
expressions for the two comparisons, with the selected subword
shown in bold in the last column.
\[
 \begin{array}{c|cc}
 h&xh&hx\\ \midrule
 w       &012312&1\mathbf{01}\mathbf{23}0\mathbf{12}10\\
 w^{-1}  &102312&\mathbf{10}1\mathbf{23}0\mathbf{12}01
 \end{array}
\]
The expressions follow by multiplying the signed permutations.
Their lengths \(6\) and \(10\) follow by the pair count in
Lemma~\ref{ord:minimum}. Thus both inequalities are strict.
The same cycle list in the odd sign coset of type \(D_4\)
will have a different answer.
\end{example}

\begin{example}[Dependence on the minimum]
Existence in Corollary~\ref{p3:exist} cannot be replaced
by a requirement on every minimum. In \(B_3\) take
\(w=012=(2,3,-1)\) and \(x=120=(-2,3,1)\) in the same
notation. The single negative three-cycle is separated, and
the displayed word has minimum length three. Nevertheless
the reduced expressions give two strict comparisons.
\[
  xw=21<0\mathbf{21}0=wx,\qquad
  xw^{-1}=0101<\mathbf0 2\mathbf{101}2=w^{-1}x .
\]
The lengths of these four expressions are \(2,4,4,6\) by
the signed inversion count. The representative in
\eqref{ord:choice} avoids this obstruction.
\end{example}

\section{The size of the obstruction and the positivity trace}
\label{mag:section}

We compute the first nonzero moment using just the cycle
lengths. In particular the formula needs no enumeration of
bipartitions. Keep \(b_i,u_i,p_i,\alpha_d,\alpha\) from
Section~\ref{p3:section} and suppose \(\alpha<\infty\).
Use commuting variables \(Z_{c,\varepsilon}\), where \(c\ge1\)
and \(\varepsilon\) is \(+\) or \(-\), identified with \(1\)
or \(-1\). For a monomial \(P=\prod_{c,\varepsilon}
Z_{c,\varepsilon}^{m_{c,\varepsilon}}\) set
\[
 \mathcal N(P)=\prod_{c,\varepsilon}
             (2c)^{m_{c,\varepsilon}}m_{c,\varepsilon}!.
\]

For \(d=b_i\) with \(\alpha_d=\alpha\), list the shorter
cycles as \(c_1\ge\cdots\ge c_h\). Select a set of positions
\(J=\{j_1<\cdots<j_r\}\) such that
\(s(J)-c_{j_r}<d\le s(J)\), where \(s(J)=\sum_{j\in J}c_j\).
Equal parts at different positions are distinguished. Put
\[
 Q_J=\prod_{a\notin J}Z_{c_a,-},\qquad
 w_J=\prod_{\nu=1}^r
   2\left(d-\sum_{\mu<\nu}c_{j_\mu}+(\nu-2)c_{j_\nu}\right).
\]
Assign to \(J\) the cost and polynomial in the following table.
The quotient by a variable in the last line removes a factor
present in \(Q_J\).
\[
\begin{array}{@{}lcl@{}}
 \toprule
 \text{Condition}&\text{Cost}&\text{Polynomial}\\
 \midrule
 s(J)>d&r&w_J Q_J Z_{s(J)-d,(-1)^{r-1}}\\
 s(J)=d,\ r\text{ odd}&r-1&w_J Q_J/(r-1)\\
 s(J)=d,\ r\text{ even},\ \delta=1&r&w_J Q_J\\
 s(J)=d,\ r\text{ even},\ \delta=0&r+1&
  \displaystyle 2(r-1) w_J
  \sum_{a>j_r}c_a\,Z_{c_a,+} Q_J/Z_{c_a,-}\\
 \bottomrule
\end{array}
\]
For an exact sum the last factor of \(w_J\) is
\(2(r-1)c_{j_r}\), so the division in the second line gives an
integer. Let \(B_i\) be the sum of the polynomials of cost
\(\alpha\). In \([P]B_i\), collect all contributions to
the same monomial before taking the coefficient. Each such
coefficient is a multiple of \(2^\alpha\), by the factors of two
in the table and in \(w_J\).

\begin{theorem}\label{mag:value}
For every nonseparated list the first nonzero even moment is
\begin{equation}\label{mag:answer}
 D_\alpha=
 \frac{(-1)^\alpha(2\alpha)!}{4^\alpha\kappa_\delta}
 \sum_{i:\,\alpha_{b_i}=\alpha}
   \left(\prod_{l>i}p_l\right)
   u_i^2(u_i-1)!(2b_i)^{u_i-1}
        \sum_P \big([P]B_i\big)^2\mathcal N(P).
\end{equation}
\end{theorem}

\begin{proof}
For \(c>0\) and \(\varepsilon\in\{1,-1\}\) let
\[
 V_c^\varepsilon
  =\sum_x(e^X_{x+c,x}+\varepsilon e^Y_{x+c,x}).
\]
The creation operators commute by \eqref{p3:sitecomm}. For their
transposes one has
\[
 [(V_c^\varepsilon)^{\mathsf t},V_e^\tau]
        ={\bf1}_{c=e}\,c(1+\varepsilon\tau)\mathrm{Id}.
\]
For \(c\ne e\) the two shifts give identical sums with
opposite signs. For \(c=e\) each board contributes its
telescoping occupation difference, as in the proof of
Theorem~\ref{p3:necessary}. The transposes kill the vacuum.
It follows by moving one transpose at a time to the right
that the vectors \(P(V)\vac\) of distinct monomials are
orthogonal with squared norms \(\mathcal N(P)\).

Fix \(i\) with \(d=b_i\) and \(\alpha_d=\alpha\).
Write \(v=\exp z\). We claim that
\[
                [z^\alpha]Y_d f_i=B_i(V)\vac .
\]
In the expansion by selections in the proof of
Theorem~\ref{p3:necessary}, the leading coefficients of the
brackets multiply to \(w_J\). The unselected letters at
\(z=0\) give \(Q_J(V)\). At a strict crossing the new shift
is \(s(J)-d\) with sign \((-1)^{r-1}\) on the second board.
For an exact sum put \(l=r-1>0\). For odd \(r\) the leading
term of \(H_l^\delta\) is \(1/(lz)\), and for even \(r\)
in types \(B,C\) it is one. This gives the first three lines.

In the last line \(H_l^0=0\), and the coefficient of \(z\)
in \(A_0(l)\) is \(2l(E_X-E_Y)\), with \(E_Z\) multiplication
by the number of boxes on board \(Z\). Indeed for one
partition \(\lambda\) the change from the vacuum in the sum
of its occupied positions is
\(\sum_j((\lambda_j-j)-(-j))=|\lambda|\). The signs of the
two boards are opposite since \(l\) is odd. Now
\[
                [E_X-E_Y,V_c^-]=cV_c^+ .
\]
Only the letters after \(j_r\) act on the vacuum before the
diagonal operator. Commuting it to the right through that
suffix gives exactly the last line. An empty suffix gives
zero. No branch of smaller cost has a nonzero contribution,
by the lower bounds and the empty-suffix argument in
Theorem~\ref{p3:necessary}. This proves the claim.

Every variable in \(B_i\) has index strictly less than \(d\).
For a strict crossing this uses \(s(J)-d<c_{j_r}<d\).
Consequently \(Y_d|_{v=1}=(V_d^-)^{\mathsf t}\) kills
\(B_i(V)\vac\). Thus in \eqref{p3:normineq} the terms with
\(j\ge2\) have order greater than \(2\alpha\) on the unit
circle. Indices with \(\alpha_{b_i}>\alpha\) already have
higher order by Theorem~\ref{p3:necessary}. The coefficient of \(t^{2\alpha}\) for \(j=1\)
uses the squared norm just computed, since \(z=\mathrm i t\).
Comparison with the left side as in
Theorem~\ref{p3:necessary} proves \eqref{mag:answer}.
\end{proof}

\subsection{An exact identity near equality}\label{shellI:section}

The full Laurent polynomial simplifies when deletion of any
one shorter cycle makes the shorter sum less than the new
length. We give a formula which allows repeated lengths on
both sides. For a list \(A\) of negative cycles write
\(\Psi_A(u)=P_A(u,u^{-1})\), indexing \(P\) by its list.
For an inner list in small rank use the sum in
Proposition~\ref{p3:normalization} as the definition, with
the same \(\delta\). Write
\[
 B_e^\pm(u)=2\pm(u^e+u^{-e}),\qquad
 C_{c,l}(u)=\left(\sum_{a=0}^{c-1}u^{al}\right)
            \left(\sum_{a=0}^{c-1}u^{-al}\right).
\]

\begin{proposition}\label{shellI:exact}
Write \(A=(c_1,\ldots,c_s)\), with \(c_1\ge\cdots\ge c_s>0\),
and append \(r\ge1\) copies of \(d>c_1\). Put
\[
 \begin{gathered}
 n=\sum_{\nu=1}^s c_\nu-d,\quad l=s-1,\quad
 e_\nu=d-\sum_{\mu<\nu}c_\mu+(\nu-2)c_\nu,\\
 p=(2d)^r r!,\qquad h=r^2(r-1)!(2d)^{r-1}.
 \end{gathered}
\]
If \(n<0\) then \(\Psi_{(A,d^r)}=p\Psi_A\).
If \(0\le n<c_s\) then \(s\ge2\) and
\begin{equation}\label{shellI:answer}
\begin{split}
 \frac{\kappa_\delta}{h}
   \big(\Psi_{(A,d^r)}-p\Psi_A\big)
 ={}&\prod_{\nu=1}^{s-1}B_{e_\nu}^-(u)\\
 &{}\times
 \begin{cases}
    2n B_{e_s}^-(u) & n>0,\\
    \delta B_{e_s}^-(u) & n=0,\ s\text{ even},\\
    B_{\delta l}^+(u) C_{c_s,l}(u)&n=0,\ s\text{ odd}.
 \end{cases}
\end{split}
\end{equation}
\end{proposition}

\begin{proof}
Use \eqref{p3:normformula} with \(f=X_{c_1}\cdots
X_{c_s}\vac\) and \(|v|=1,\ u=v^2\). The term with
\(j=0\) gives \(p\kappa_\delta\Psi_A\). The others vanish
by energy for \(n<0\), and only \(h\|Y_df\|^2\) remains
when \(0\le n<c_s\), since \(n<d\).

In the commutator expansion of Theorem~\ref{p3:necessary}
one must select every position, because any proper subset
has sum less than \(d\). Thus
\[
                Y_df=\prod_{\nu=1}^s[e_\nu]_v\, A_n(l)\vac .
\]
For \(n>0\) the last vector has squared norm \(2n\).
There are \(n\) choices of an initial site on each diagram,
with distinct outputs and coefficients of modulus one.
Also \(\lvert[e_\nu]_v\rvert^2=B_{e_\nu}^-(u)\).
For \(n=0\) first use \eqref{p3:vacrules} at \(v>1\)
and continue the rational identity to the circle. Here
\(e_s=l c_s\). For odd \(l\) the vacuum scalar is
\(\delta\). For even \(l\) we have
\[
   [e_s]_v H_l^\delta
    =(v^{\delta l}+v^{-\delta l})
        v^{-(c_s-1)l}\sum_{a=0}^{c_s-1}v^{2al}.
\]
This is a Laurent polynomial even where \([l]_v=0\).
Taking its squared modulus proves the last line.
The equalities on the unit circle prove the Laurent identities.
\end{proof}

\begin{example}
For \((3,1,1,1)\) the unique selection of cost two uses all
three positions. Its factors are \(4,4,4\), and \(B_i=32\).
Thus \(D_2=1536\) in types \(B,C\) and \(768\) in split
type \(D\). In contrast, for \((2,1,1)\) the exact two-part
selection in \({}^2D_4\) has empty suffix, so all the moments
vanish.
\end{example}

\begin{example}[The equality case and its neighbours]\label{ex:equality}
The table gives the first possible obstruction for several
cycle lists. We write \(\infty\) when every \(D_r\) vanishes.
The last column is the order of the Weyl group centralizer.
\[
\begin{array}{lcccr}
 \toprule
  \text{Type}&\text{Lengths}&(M(b),k(b))\text{ at the largest }b
                    &\alpha& |C_W(w\theta)|\\
 \midrule
 B_3,C_3&(2,1)&(1,1)&\infty&8\\
 B_4,C_4&(2,1,1)&(2,2)&2&32\\
 {}^2D_4&(2,1,1)&(2,2)&\infty&16\\
 D_6&(2,2,1,1)&(2,2)&\infty&128\\
 D_6&(3,1,1,1)&(3,3)&2&144\\
 D_5&(2,1,1,1)&(3,3)&3&96\\
 D_8&(3,1^5)&(5,5)&2&11520\\
 C_8&(4,1^4)&(4,4)&4&3072\\
 D_9&(4,1^5)&(5,5)&5&15360\\
 \bottomrule
\end{array}
\]
In \(D_8\) the exact triple \(1,1,1\) has cost two, while
strict excess needs four entries. In the last row an exact
sum has even cardinality, so five entries are necessary.
\end{example}

\begin{example}[Arbitrarily late detection]\label{ex:late}
For even \(d\ge2\) take the split class \((d,1^{d+1})\)
in type \(D_{2d+1}\). There is an exact identity
\[
 P(u,u^{-1})=d\,2^{d+1}(d+1)!+
                    (2-u^{d-1}-u^{1-d})^{d+1}.
\]
Indeed in \(Y_d X_1^{d+1}\vac\) each commutator in the preceding
proof has coefficient \([d-1]_v\). A surviving branch must
select the first \(d\) letters, since \(A_0(d-1)\) kills the
vacuum. On \(X_1\vac\) this diagonal operator multiplies the
two one-box vectors by \([d-1]_v\) and \(-[d-1]_v\),
respectively, by the two choices of \(\eta_Z\). Thus
\[
       Y_d X_1^{d+1}\vac=[d-1]_v^{d+1}A_1(d)\vac .
\]
Both sides are Laurent polynomials, so the equality holds on
the unit circle, where \(\|A_1(d)\vac\|^2=2\).
Use \eqref{p3:normineq} with \(\kappa_0=2\) to obtain the
identity. Consequently
\(D_{d+1}=-(2d+2)!(d-1)^{2d+2}\), and every preceding moment
vanishes. In particular no fixed finite list of these moments
detects all failures of parity disjointness.
\end{example}

\subsection{Specializing the two weights to the same variable}

In split type, the trace \(N_w(u)=N^{w,w}(u)\) of
\(h\mapsto T_whT_{w^{-1}}\)
equals \(P(u,u)\). Indeed on a simple matrix algebra the trace
of \(h\mapsto AhB\) is \(\operatorname{Tr}(A)\operatorname{Tr}(B)\).
In the orthogonal models above each simple generator is symmetric,
including its restriction to an invariant eigenspace of \(\Omega\)
for the even-sign algebra. Thus \(T_{w^{-1}}=T_w^{\mathsf t}\)
and the traces of these two matrices agree. Sum over the simple
summands and use \eqref{p3:dmr}, as in \cite[\S1(a)]{LusPos}.

\begin{example}[A positive class with both parities]\label{ex:positive}
Take \(B_6\) or \(C_6\) and the cycle lengths \(3,1,1,1\).
The minimum has length \(18\), and \eqref{moment:index} gives
\(\alpha=2\). For the low coefficients of the one-variable
trace see \cite[Example~5.2]{ZClass}, and for the full
polynomial see \cite[Example~3.7]{ZPart}. We compute the two-variable
pairing to test the conjecture in \cite[\S7]{LusPos}.

Write \(S(u)\) for the vector after the three singleton steps.
If \(c(\xi)\) denotes the sum of the contents of the boxes of
a partition \(\xi\), and \(p_{\xi\eta}\) the number of standard
bitableaux, then
\[
 S_{\xi\eta}(u)=(-1)^{|\eta|}p_{\xi\eta}
             u^{3+|\xi|+c(\xi)+c(\eta)} .
\]
The exponent adds the three prefix sizes, contents and colour
shifts in \eqref{p3:up}. Here are all ten entries, with
\(\varnothing\) denoted by a dash and commas suppressed inside
a diagram.
\[
\begin{array}{@{}c|rrrrr@{}}
 (\xi,\eta)&(-,111)&(-,21)&(-,3)&(1,11)&(1,2)\\
 S_{\xi\eta}(u)&-1&-2u^3&-u^6&3u^3&3u^5\\
 \midrule
 (\xi,\eta)&(111,-)&(21,-)&(3,-)&(11,1)&(2,1)\\
 S_{\xi\eta}(u)&u^3&2u^6&u^9&-3u^4&-3u^6
\end{array}
\]
Set \(R(u)=R_3(3;u)\) and \(t=uv\). In
\(S(u)^{\mathsf t}R(u)^{\mathsf t}R(v)S(v)\), commute the
two middle operators. The commutator in \eqref{p3:sitecomm}
is diagonal, with entry \(tC_\xi(t)+C_\eta(t)\), where
\[
 \begin{split}
 C_\xi(t)&=\sum_x
        (\mathbf1_{x\in S_\xi}-\mathbf1_{x+3\in S_\xi})t^{6+x}\\
 &=t^3(1+t+t^2)+(t^3-1)
          \sum_{i\ge1}\big(t^{3+\xi_i-i}-t^{3-i}\big),
 \qquad S_\xi=\{\xi_i-i:i\ge1\}.
 \end{split}
\]
The second line subtracts the negative tail before shifting
indices. Thus the diagonal operator contributes
\(D(t)=\sum_{\xi,\eta} S_{\xi\eta}(u)S_{\xi\eta}(v)
 (tC_\xi+C_\eta)\). Inserting the ten entries gives
\[
 \begin{array}{c|rrrrrrrrrr}
  a&0&1&2&3&4&5&6&7&8&9\\
  {[t^a]D}&1&0&0&-1&16&2&34&9&69&28
 \end{array}
 \qquad [t^{18-a}]D=[t^a]D .
\]
For the remaining product \(R(v)^{\mathsf t}S(u)\) has energy
zero. Its vacuum coefficient comes from the three pure hooks
in each colour. The \(Y\)-hooks contribute
\(v^3-2u^3v^4+u^6v^5\) and the \(X\)-hooks contribute \(u^3v\)
times that sum. With \(H(z)=(1-z)^2(1+z)\) this gives
\[
       P(u,v)=D(uv)+(uv)^3 H(u^3v)H(uv^3).
\]
In particular \(G_{5,5}=2\), \(G_{5,9}=-1\). On the diagonal
we obtain
\[
 \begin{aligned}
 N_w(u)={}&1+u^{36}+16(u^8+u^{28})+34(u^{12}+u^{24})\\
          &+8(u^{14}+u^{22})+69(u^{16}+u^{20})+32u^{18}.
 \end{aligned}
\]
This is a positive class. Nevertheless at weights \(10,18\) the
pairing is negative. In fact \(U_{10}\) has exactly two distinct
constituents with coefficients of absolute value one. They are
both self-dual, since otherwise they would be a dual pair and
the pairing with the self-dual \(U_{18}\) would be even.
At least one has opposite signs at the two weights. It therefore
occurs in both parities for every \(q\), in particular for
\(\operatorname{Sp}_{12}(q)\).
\end{example}

\subsection{Positive classes and the first nonzero moment}

The distinction between the two specializations \(P(u,u)\) and
\(P(u,u^{-1})\) persists even if one restricts to positive
classes. We first describe the range of classes to be tested.

\begin{corollary}\label{pos:range}
In an irreducible split classical Weyl group, let the class of
a minimum \(w\) be positive and different from the identity.
In type \(A\) its cohomology is disjoint. In types \(B,C,D\)
the class consists of negative cycles and both parity tests
are equivalent to \eqref{ord:separation}. Conversely, in these
three types every separated list of negative cycles belonging
to the group is positive.
\end{corollary}

\begin{proof}
By \cite[Theorem~1.1(A)]{ZClass} the class is elliptic.
For \(S_n\) this means a single \(n\)-cycle. Its minimum
length is \(n-1\), since a transposition decreases the
number of cycles by at most one and the product of successive
simple reflections attains the bound. No simple reflection
can be omitted from a reduced expression of such a cycle,
as that would preserve a proper initial interval. Hence every
minimum is a Coxeter element, and the assertion follows from
\cite{LusCox}. In the signed types use Theorem~\ref{p3:main}.
For the converse, separation gives \(G_{ab}\ge0\) by the
parity test, and \(D_1=0\) by Theorem~\ref{p3:necessary}.
Thus every off-diagonal entry vanishes, giving
\(N_w(u)=\sum_a G_{aa}u^{2a}\).
For the implication from the dual parity condition to
positivity see already \cite[\S7]{LusPos}.
\end{proof}

The last assertion recovers the sufficient condition of
\cite[Proposition~4.2]{ZPart} and includes the even-cardinality
equality in type \(D\). We can also make the failure of the
converse to that assertion precise for three parts.

\begin{corollary}\label{pos:triples}
For negative cycle lengths \(a\ge b\ge c>0\) in types
\(B,C\), positivity holds and both parity tests fail exactly
when
\[
                 0<a-b\le c,\qquad a-b\equiv0\pmod2 .
\]
\end{corollary}
\begin{proof}
By \cite[Theorem~1.1(A)]{ZPart} positivity is equivalent
to \(a-b\) even or \(a>b+c\). Separation holds for \(a=b\).
For \(a>b\) the inner pair is always separated, and the
remaining test is \(a>b+c\). Apply Theorem~\ref{p3:main}.
\end{proof}

For instance \((d+2,d,2)\) works for every \(d\ge2\).
Here the first nonzero moment is \(D_2\). In the following
family even its index is unbounded.

\begin{theorem}\label{pos:late}
For \(r\ge3\) let \(\lambda_r\) have largest part \(2^r-3\)
and the \(r-1\) parts \(2^j\), \(1\le j<r\). Work in split
type \(B,C\), or in split type \(D\) when \(r\) is even.
For every positive integer \(t\) the list \(t\lambda_r\) has
\(\alpha=r-1\) and
\begin{equation}\label{pos:exact}
 D_{r-1}=\frac{(-1)^{r-1}2(2r-2)!}{\kappa_\delta}
          t^{2r-1}\prod_{\nu=1}^{r-1}(\nu 2^{r-\nu}-3)^2 .
\end{equation}
For each \(r\) the class is positive for all sufficiently
large even \(t\). Thus no fixed finite initial segment of
the moments detects all failures within the positive classes.
\end{theorem}

\begin{proof}
Every shorter part exceeds the sum of those below it. Their
total is \((2^r-2)t\), exceeding the largest part by \(t\).
Removing even the smallest part makes the sum strictly smaller
than the largest part. Thus \eqref{moment:index} gives
\(\alpha=r-1\) and there is just one set \(J\) in
Theorem~\ref{mag:value}. For \(c_\nu=2^{r-\nu}t\) the
\(\nu\)-th factor of \(w_J\) is \(2t(\nu2^{r-\nu}-3)\).
The monomial is a single variable of size \(t\), with
\(\mathcal N=2t\). This proves \eqref{pos:exact}.

The subset sums of the shorter parts of \(\lambda_r\)
are exactly the even integers from \(0\) to \(2^r-2\),
each once by binary expansion. Including the largest part
gives distinct odd integers. The minimum distance between
two distinct sums is one, so the first assertion of
\cite[Theorem~1.1(B)]{ZPart} applies. The type \(D\)
parity requirement is exactly that \(r\) be even.
\end{proof}

For \(r=3\) this is \((5t,4t,2t)\), already positive for
every even \(t\) by Corollary~\ref{pos:triples}, with
\(D_2=48t^5\) in \(B,C\). For \(r=4\) the list
\((13t,8t,4t,2t)\) has \(D_1=D_2=0\) and \(D_3<0\)
in all three types. In each case the failure of both parity
conditions holds for every prime power \(q\).

\subsection{A primitive family with every dilation positive}

The preceding use of \cite[Theorem~1.1(B)]{ZPart} leaves
a threshold on \(t\). We now give different partitions
for which every dilation works, starting with a partition
whose parts have greatest common divisor one. The proof
uses a comparison of coefficients in the one-variable trace.

\begin{theorem}\label{prim:main}
Let \(r=m+1\ge3\), and let \(t\) be any positive integer. Put
\[
 \begin{gathered}
 c=(4^{m+1}+1)t,\quad c_i=3^{i-1}c\quad(1\le i\le m),\quad
 S_i=\sum_{j=1}^i c_j,\quad S=S_m,\\
 f=\begin{cases}t&r\text{ odd},\\ 2t&r\text{ even},\end{cases}
 \qquad a=S-f .
 \end{gathered}
\]
The list \((a,c_m,\ldots,c_1)\) is positive in \(B,C\)
and, for even \(r\), in split \(D\). It fails both parity
tests for all \(q\), with \(\alpha=m\). Its parts have
greatest common divisor \(t\).
\end{theorem}

\begin{proof}
The gcd is \(\gcd(c,f)=t\). Since \(0<f<c/2\), the
largest part is \(a\). The other parts satisfy
\(c_i>S_{i-1}\), with \(S_0=0\), and every proper
subset of them has sum less than \(a\). Thus the assertion
on the moments and parities follows from
\eqref{moment:index} and Theorems~\ref{p3:main} and~\ref{p3:necessary}.

All parts have the parity of \(t\). Any two different
subset sums of the \(c_i\) differ by at least \(c\), by
uniqueness of ternary expansion after division by \(c\).
Adjoining \(a\) adds a translate of these sums by \(S-f\).
The closest pair across the two sets is \(S,a\), since all
other distances across them are at least \(c-f>f\).
Thus \cite[Theorem~5.5]{ZPart} already gives positivity
for all sufficiently large \(t\), even or odd. For \(m=2\)
the triple criterion of \cite[Theorem~1.1(A)]{ZPart}
also works for every \(t\), since \(a-c_2=c_1-t\) is even.
We give a uniform argument for all \(m,t\).

Write \(F=F_{(c_m,\ldots,c_1)}(u)\) in the ribbon model
and \(R=R_a(S;u)\), and let \(w\) be a minimum of the
class. The operator \(R\) and its transpose act on the
whole configuration space with \(S\) fixed. Every final
configuration in \(F\)
is reached by at most one path. Indeed two different
removals of the last size \(c_i\) would have disjoint
endpoints, since their sources are occupied and their
destinations vacant. Both could then be made, contrary
to \(S_i<2c_i\). Apply this argument successively
from \(i=m\) down to one.

Let \(U,D\) be the sums of the squares of the monomials
of the individual paths that follow \(F\) by one move
of \(R,R^{\mathsf t}\), respectively, before collecting
paths with the same final configuration. As in
\cite[(4.3)]{ZPart}, the diagonal commutator gives
\begin{equation}\label{prim:compare}
 \kappa_\delta N_w(u)
     =U-D+(R^{\mathsf t}F)^{\mathsf t}(R^{\mathsf t}F).
\end{equation}
Indeed \(R^{\mathsf t}R-RR^{\mathsf t}\) is diagonal by
\eqref{p3:sitecomm}, with diagonal entries equal to the
differences of the corresponding sums of squares. The path
uniqueness for \(F\) therefore identifies its quadratic
form with \(U-D\). The last term of \eqref{prim:compare}
minus \(D\) consists of ordered pairs of distinct downward
paths with the same endpoint.

\smallskip
\noindent\emph{Bounding the possible negative coefficients.}
The endpoint of a downward path has energy \(f\). On each
of the two diagrams separate the sites by their residue
modulo \(c\), calling each progression a runner. The
charge of a runner is the number of occupied nonnegative
sites minus the number of vacant negative sites. It is
zero before the last move, since all earlier lengths are
multiples of \(c\). The last move changes just two charges
in one diagram by \(1,-1\), since \(a\not\equiv0\bmod c\).
In a partition of size at most \(f\), every site differing
from the vacuum lies in \([-f,f-1]\), by the row and column
bounds on its diagram. These sites are distinct modulo \(c\).
Thus exactly one particle \(x\ge0\) and one hole \(x-f<0\)
remain in the same diagram, with \(0\le x<f\). Their distance
is \(f\) by energy.

Put \(L=S/c\). Reversing the downward move must take a
particle from the runner of \(x\) to the runner of \(x-f\).
Its source and destination are necessarily
\[
                  x-jc,\qquad x-f+(L-j)c,\quad 0\le j\le L .
\]
Indeed the first site must be occupied and the second vacant.
Take level zero at \(x\) on the first runner and at \(x-f\)
on the second. Relative to the original vacuum, the two resulting runners
represent a column of \(j\) boxes and a row of \(L-j\)
boxes, respectively, when read in units of \(c\).
On the first runner this amounts to moving the hole from
level \(0\) to level \(-j\), and on the second to moving
the top particle up \(L-j\) levels. All other runners are
unchanged. A move of length \(c_i\) adds a ribbon of
\(3^{i-1}\) boxes on one runner. It can only extend this
column or row, as each runner diagram only grows. Thus a
downward path to the given endpoint is specified uniquely
by the subset \(I\subseteq\{1,\ldots,m\}\) of steps assigned
to the row. In particular \(L-j=\sum_{i\in I}3^{i-1}\), so only
values of \(L-j\) with ternary digits \(0,1\) can arise.

Write \(\epsilon=\delta\) in diagram \(X\) and \(0\) in
\(Y\). The exponent of the path monomial is
\begin{equation}\label{prim:cost}
 a+r(x+\epsilon)+\sum_{i\in I}A_i,\qquad
 A_i=S_i-f+(m+1-i)c_i .
\end{equation}
In fact the exponent of step \(i\) in \eqref{p3:up} is
\[
 x+\epsilon+\sum_{\substack{k<i\\ k\in I}}c_k
                  +{\bf1}_{i\in I}(S_i-f),
\]
since the destination is either the current hole in the
column or the new end of the row. The last transposed
move contributes \(a+x+\epsilon+\sum_{i\in I}c_i\).
Adding proves \eqref{prim:cost}.

All \(A_i\) are even, since \(c_i\equiv t\bmod2\) and
\(f\equiv rt\bmod2\). They are strictly increasing, as
\(A_{i+1}-A_i=(m+1-i)(c_{i+1}-c_i)\).
Write \(C=\sum_i(m+1-i)c_i\). Then \(\sum_i A_i=2C-mf\)
and \(\ell_\delta(w)=a+S+2C-r(1-\delta)\) by
Lemma~\ref{ord:minimum}. The smallest exponent in
\eqref{prim:cost} is bounded below by \(a\), the largest
above by \(\ell_\delta(w)-a\), by taking \(x=f-1\) and
\(\epsilon=\delta\) in the upper bound. For two distinct
subsets at least one includes a term of size at least \(A_1\),
and at least one omits such a term. The cross terms therefore
have even exponents \(2J\) with
\[
 J_0\le J\le\ell_\delta(w)-J_0,\qquad
 J_0=a+\tfrac12 A_1=S+\tfrac12(rc-3f).
\]
At any fixed \(J\), each diagram and each ordered pair of
subsets determine \(x\) by \eqref{prim:cost}. The absolute
value of the negative contribution is at most \(2\cdot4^m\).

\smallskip
\noindent\emph{Supplying positive terms.}
In \(U\), take all \(m\) shorter steps in one diagram.
Start with the hook whose particle ends at \(x\), \(0\le x<c\).
At each subsequent step either move the particle upwards
or extend the leg by filling the hole from below. Let
\(E\subseteq\{2,\ldots,m\}\) be the upwards choices.
For the last step choose any hook in the other diagram,
ending at \(z\), \(0\le z<a\). These are distinct paths
as the diagram, \(x,z,E\) vary. They give powers \(u^{2J}\)
with
\[
 J=S+e+mx+z+\sum_{i\in E}B_i,\qquad
 B_i=S_i+(m-i)c_i ,
\]
where \(e=m\delta\) or \(\delta\) according to the first
diagram. Indeed before step \(i>1\) the particle is at
\(x+\sum_{k<i,\,k\in E} c_k\) and the hole lies \(S_{i-1}\)
below it. Inserting either destination in \eqref{p3:up}
and adding the last exponent gives the formula.

Put \(H=4^m\le c/4\). Every integer \(d\) in
\[
              m(H-1)\le d\le a-1+m(c-H)
\]
has at least \(H\) representations \(d=mx+z\) in the
indicated ranges. Take \(H\) consecutive \(x\)'s starting
at \(\max(0,\lceil(d-a+1)/m\rceil)\). If the start is
positive, the first \(z\) is at least \(a-m\) and the
last is at least \(a-mH>0\), since \(S\ge mc\).
For start zero the lower endpoint gives the claim.
The upper endpoint ensures \(x<c\).

This interval has \(a+m(c-2H+1)>S\) integers. Each
\(B_i\le S\), so translating by successive partial sums
of \(B_2,\ldots,B_m\) covers the entire interval between
the extreme translates. Since \(\sum_{i=2}^m B_i=2C-S-mc\),
after adding \(S+e\) the endpoints are
\(S+e+m(H-1)\) and \(a+2C+e-1-mH\).
For either diagram this contains
\([S+mH,\ell_\delta(w)-S-mH]\), since
\(e\le m\) and \(e+r(1-\delta)\ge1\).
Finally \(J_0\ge S+mH\) because \(f<c/2\) and \(m\ge2\).
Hence every possibly negative coefficient is covered by
at least \(2H=2\cdot4^m\) terms of \(U\).
Equation~\eqref{prim:compare} proves positivity.
\end{proof}

For instance \(m=2,t=1\) gives \((259,195,65)\).
At \(m=3,t=1\) one obtains \((3339,2313,771,257)\),
which is admissible also in split type \(D\).


\begin{thebibliography}{99}\small\raggedright\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem{DL}
P. Deligne and G. Lusztig,
\href{https://doi.org/10.2307/1971021}{Representations of reductive groups over finite fields},
\emph{Ann. of Math.} (2) \textbf{103} (1976), 103--161.

\bibitem{LusCox} G.~Lusztig,
\href{https://doi.org/10.1007/BF01408569}{Coxeter orbits and eigenspaces of Frobenius},
\emph{Invent. Math.} \textbf{38} (1976/77), 101--159.

\bibitem{Luslongest} G.~Lusztig,
\emph{Representations of finite Chevalley groups},
CBMS Regional Conference Series in Mathematics \textbf{39}, AMS, 1978.

\bibitem{BMM} M.~Brou\'e, G.~Malle and J.~Michel,
\href{https://www.numdam.org/item/AST_1993__212__7_0/}{Generic blocks of finite reductive groups},
\emph{Ast\'erisque} \textbf{212} (1993), 7--92.

\bibitem{BM97}
M.~Brou\'e and J.~Michel, \href{https://doi.org/10.1007/978-1-4612-4124-9_4}{Sur certains \'el\'ements r\'eguliers des groupes de Weyl et les vari\'et\'es de Deligne--Lusztig associ\'ees}, in \emph{Finite reductive groups, related structures and representations}, Progress in Mathematics \textbf{141}, Birkh\"auser, 1997, 73--139.

\bibitem{DMR} F.~Digne, J.~Michel and R.~Rouquier,
Cohomologie des vari\'et\'es de Deligne--Lusztig,
\emph{Adv. Math.} \textbf{209} (2007), 749--822, \href{https://arxiv.org/abs/math/0410454}{arXiv:math/0410454}.

\bibitem{DMEnd}
F.~Digne and J.~Michel,
\href{https://doi.org/10.1017/S0027763000009260}{Endomorphisms of Deligne--Lusztig varieties},
\emph{Nagoya Math. J.} \textbf{183} (2006), 35--103,
\href{https://arxiv.org/abs/math/0509011}{arXiv:math/0509011}.

\bibitem{PDM}
F.~Digne and J.~Michel, Parabolic Deligne--Lusztig varieties,
\emph{Adv. Math.} \textbf{257} (2014), 136--218, \href{https://arxiv.org/abs/1110.4863}{arXiv:1110.4863}.

\bibitem{BDR} C.~Bonnaf\'e, O.~Dudas and R.~Rouquier,
Translation by the full twist and Deligne--Lusztig varieties,
\emph{J. Algebra} \textbf{558} (2020), 129--145, \href{https://arxiv.org/abs/1810.09403}{arXiv:1810.09403}.

\bibitem{Eteve} A.~Eteve,
On the Brou\'e--Digne--Michel conjectures: disjointness of the
cohomology groups, \href{https://arxiv.org/abs/2611.16017v3}{arXiv:2611.16017v3}.

\bibitem{BZhang} B.~Zhang, The Kessar--Linckelmann refinement of
Brou\'e's abelian defect group conjecture and the Brou\'e--Digne--Michel
conjectures, \href{https://hexagonmath.org/2612.03665v1}{Hexagon 2612.03665v1}
(2026), also deposited at \href{https://doi.org/10.5281/zenodo.25401537}{Zenodo 25401537}.

\bibitem{LusPos}
G.~Lusztig,
\href{https://doi.org/10.21915/BIMAS.2020401}{Positive conjugacy classes in Weyl groups},
\emph{Bull. Inst. Math. Acad. Sin. (N.S.)} \textbf{15} (2020), 277--285,
\href{https://arxiv.org/abs/1805.03772}{arXiv:1805.03772}.

\bibitem{LusProblems} G.~Lusztig,
\href{https://ems.press/content/serial-article-files/11809\#page=3}{Open problems on Iwahori--Hecke algebras},
Problem Corner, II(B), \emph{EMS Newsletter} \textbf{117}
(2020), 55--56, \href{https://arxiv.org/abs/2006.08535}{arXiv:2006.08535}.

\bibitem{ZClass} Y.~Zhang, Ellipticity and the classification of positive
conjugacy classes in Weyl groups,
\href{https://hexagonmath.org/2612.04752v1}{Hexagon 2612.04752v1} (2026).

\bibitem{ZPart} Y.~Zhang, Combinatorial criteria and structural properties
of positive partitions in Weyl groups,
\href{https://hexagonmath.org/2612.04754v1}{Hexagon 2612.04754v1} (2026).

\bibitem{GP} M.~Geck and G.~Pfeiffer,
\emph{Characters of finite Coxeter groups and Iwahori--Hecke algebras},
London Mathematical Society Monographs, New Series \textbf{21},
Oxford University Press, 2000.

\bibitem{HN}
X. He and S. Nie,
\href{https://doi.org/10.1215/00127094-1902382}{Minimal length elements
of finite Coxeter groups},
\emph{Duke Math. J.} \textbf{161} (2012), 2945--2967.
\href{https://arxiv.org/abs/1108.0282}{arXiv:1108.0282}.

\bibitem{HRclassical}
T. Halverson and A. Ram,
\href{https://soimeme.org/~arunram/Publications/1996TAMSv348n10p3967.pdf}{Murnaghan--Nakayama
rules for characters of Iwahori--Hecke algebras of classical type},
\emph{Trans. Amer. Math. Soc.} \textbf{348} (1996), 3967--3995.

\bibitem{HR}
T. Halverson and A. Ram,
\href{https://doi.org/10.4153/CJM-1998-009-x}{Murnaghan--Nakayama rules
for characters of Iwahori--Hecke algebras of the complex reflection
groups \(G(r,p,n)\)},
\emph{Canad. J. Math.} \textbf{50} (1998), 167--192.
\href{https://arxiv.org/abs/math/9511222}{arXiv:math/9511222}.

\bibitem{Springer} T.~A.~Springer,
\emph{Linear algebraic groups}, 2nd ed.,
Progress in Mathematics \textbf{9}, Birkh\"auser, 1998.

\bibitem{Bjorner} A.~Bj\"orner and F.~Brenti,
\emph{Combinatorics of Coxeter groups},
Graduate Texts in Mathematics \textbf{231}, Springer, 2005.

\bibitem{Paris} L.~Paris,
\href{https://doi.org/10.1007/s00014-002-8353-z}{Artin monoids inject in their groups},
\emph{Comment. Math. Helv.} \textbf{77} (2002), 609--637,
\href{https://arxiv.org/abs/math/0102002}{arXiv:math/0102002}.

\bibitem{Milne} J.~S.~Milne,
\emph{\'Etale cohomology},
Princeton Mathematical Series \textbf{33}, Princeton University Press, 1980.

\bibitem{DeligneWeilII} P.~Deligne,
\href{https://doi.org/10.1007/BF02684780}{La conjecture de Weil, II},
\emph{Publ. Math. IH\'ES} \textbf{52} (1980), 137--252.

\bibitem{DeligneCycles} A.~Grothendieck, written up by P.~Deligne,
La classe de cohomologie associ\'ee \`a un cycle,
in \emph{Cohomologie \'etale (SGA 4\(\frac12\))},
Lecture Notes in Mathematics \textbf{569}, Springer, 1977, 129--153.

\bibitem{BBDperverse} A.~Beilinson, J.~Bernstein and P.~Deligne,
Faisceaux pervers, \emph{Ast\'erisque} \textbf{100} (1982), 5--171.

\bibitem{Lang} S.~Lang,
\href{https://doi.org/10.2307/2372673}{Algebraic groups over finite fields},
\emph{Amer. J. Math.} \textbf{78} (1956), 555--563.

\bibitem{LusPath} G.~Lusztig,
\href{https://www.math.sinica.edu.tw/bulletins/20114/2011401.pdf}{On certain
varieties attached to a Weyl group element},
\emph{Bull. Inst. Math. Acad. Sin. (N.S.)} \textbf{6} (2011), 377--414,
\href{https://arxiv.org/abs/1012.2074}{arXiv:1012.2074}.

\bibitem{LO} Y.~Laszlo and M.~Olsson,
\href{https://doi.org/10.1007/s10240-008-0012-5}{The six operations for sheaves
on Artin stacks II: adic coefficients},
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{107} (2008), 169--210.

\bibitem{DeligneBraid}
P.~Deligne,
\href{https://publications.ias.edu/sites/default/files/Number74.pdf}{Action du
groupe des tresses sur une cat\'egorie},
\emph{Invent. Math.} \textbf{128} (1997), 159--175.

\bibitem{Rickard} J.~Rickard,
\href{https://doi.org/10.1007/BF02698896}{Finite group actions and
\'etale cohomology}, \emph{Publ. Math. Inst. Hautes \'Etudes Sci.}
\textbf{80} (1994), 81--94.

\bibitem{DigneCocycle}
F.~Digne, Pr\'esentation des groupes de tresses purs et de certaines de
leurs extensions, \href{https://arxiv.org/abs/1511.08731v3}{arXiv:1511.08731v3}.

\bibitem{DigneGomi}
F.~Digne and Y.~Gomi,
\href{https://doi.org/10.1142/S0218216501001037}{Presentation of pure
braid groups}, \emph{J. Knot Theory Ramifications}
\textbf{10} (2001), 609--623.

\bibitem{HartRowley}
S.~B.~Hart and P.~J.~Rowley,
\href{https://doi.org/10.1515/jgth-2018-0016}{Maximal length elements of excess
zero in finite Coxeter groups}, \emph{J. Group Theory}
\textbf{21} (2018), 817--837, \href{https://arxiv.org/abs/1503.05326}{arXiv:1503.05326}.

\bibitem{LusUnip} G.~Lusztig,
From conjugacy classes in the Weyl group to unipotent classes,
\emph{Represent. Theory} \textbf{15} (2011), 494--530,
\href{https://arxiv.org/abs/1003.0412}{arXiv:1003.0412}.

\bibitem{OP}
A.~Okounkov and R.~Pandharipande,
\href{https://doi.org/10.4007/annals.2006.163.517}{Gromov--Witten theory, Hurwitz theory, and completed cycles},
\emph{Ann. of Math.} (2) \textbf{163} (2006), 517--560,
\href{https://arxiv.org/abs/math/0204305}{arXiv:math/0204305}.

\end{thebibliography}
\end{document}